\documentclass[a4paper]{amsart}
\usepackage{fullpage}
\usepackage{amsmath,amssymb,mathtools,booktabs,tikz}
\usetikzlibrary{arrows.meta,positioning,calc,fit}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage{needspace}
\usepackage{tabularx,array}
\usepackage[hypertexnames=false]{hyperref}
\usepackage{doi}
\usepackage{float}
\hypersetup{colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue,
  pdftitle={The pure-state Stone-Weierstrass problem and separable Banach quotients},
  pdfkeywords={pure state, Stone-Weierstrass problem, factor representation, maximal abelian subalgebra}}
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\newtheorem{problem}[thm]{Problem}
\newlength{\SWrefwidth}
\newcommand{\C}{\mathbb C}
\newcommand{\BH}{\mathcal B(H)}
\newcommand{\U}{\mathcal U}
\newcommand{\X}{\mathcal X}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\step}[1]{\smallskip\noindent\emph{Step #1.}\enspace}
\title[On the Stone--Weierstrass problem]{On the  Stone--Weierstrass problem}
\author{Teng Zhang}
\address{School of Mathematics and Statistics, Xi'an Jiaotong University, Xi'an 710049, P. R. China}
\email{teng.zhang@stu.xjtu.edu.cn}
\begin{document}

\begin{abstract}
Let $A$ be a $C^*$-algebra and let $B$ be a $C^*$-subalgebra
of $A$. Suppose that $B$ separates the points of $P(A)\cup\{0\}$,
where $P(A)$ denotes the pure state space of $A$. We prove that
$B=A$ whenever either $B$ or the quotient Banach space $A/B$
is separable. In particular, this gives an affirmative answer
to the noncommutative Stone--Weierstrass problem for separable
$C^*$-algebras.
\end{abstract}
\maketitle

\section{Introduction}

The classical Stone--Weierstrass theorem asserts that if \(A\) is a
commutative \(C^*\)-algebra and \(B\) is a \(C^*\)-subalgebra of \(A\)
that separates the points of \(P(A)\cup\{0\}\), where \(P(A)\) denotes
the pure state space of \(A\), then \(B=A\). In 1951, Kaplansky~\cite{Kap51} posed
the following noncommutative analogue, now known as \emph{the Stone--Weierstrass problem}.

\begin{problem}[Kaplansky]
\label{prob:SW}
Let \(A\) be a \(C^*\)-algebra and let \(B\) be a \(C^*\)-subalgebra
of \(A\). If \(B\) separates the points of \(P(A)\cup\{0\}\),
must \(B=A\)?
\end{problem}

For more than seventy years, Problem~\ref{prob:SW} has remained
one of the central open problems in the theory of operator algebras. 
Some of the known special cases and related results on
Problem~\ref{prob:SW} are summarized in Table~\ref{tab:SW}.

\begin{table}[htbp]
\centering
\small
\renewcommand{\arraystretch}{1.12}
\setlength{\tabcolsep}{5pt}
\settowidth{\SWrefwidth}{Longo~\cite{Lon84}, Popa~\cite{Pop84}}
\addtolength{\SWrefwidth}{2pt}
\begin{tabularx}{0.92\linewidth}{
|>{\raggedright\arraybackslash}X
|>{\centering\arraybackslash}p{\SWrefwidth}|}
\hline
Hypotheses & Reference \\
\hline

\(A\) or \(B\) is of type~I
& Kaplansky~\cite{Kap51} \\

\(1_A\in B\) and there exists a norm-one projection from \(A\) onto \(B\)
& Akemann~\cite{Ake69} \\

\(A\) is separable, \(1_A\in B\), and there exists a completely
positive map \(A\to B^{**}\) fixing \(B\) (in particular,
\(B\) has the weak expectation property)
& Sakai~\cite{Sak70} \\

\(A\) is separable and \(B\) is a UHF algebra
& Sakai~\cite{Sak70} \\

\(A=C^*(B,x_0)\), where \(x_0\) belongs to the self-adjoint
part \(A_{\mathrm{sa}}\) and \([x_0,B]\subseteq B\)
& Elliott~\cite{Ell72} \\

\(1_A\in B\) and there exists a sequence of norm-one linear
maps \(L_n:A\to B\) such that \(L_n(b)\to b\) weakly for
every \(b\in B\)
& Bunce~\cite{Bun80} \\

\(1_A\in B\) and \(B\) is separable and nuclear
& Bunce~\cite{Bun80} \\

\(B=C_r^*(\mathbb F_2)\subseteq A\subseteq L(\mathbb F_2)\)
& Bunce~\cite{Bun80} \\

\(A\) is separable, \(1_A\in B\), and every cyclic
representation of \(B\) admits a unique extension to
\(A\) on the same Hilbert space
& Anderson--Bunce~\cite{AB81} \\

\(A\) is separable, \(1_A\in B\), and the von Neumann algebra
generated by the GNS representation of every state of \(B\)
contains a regular maximal abelian self-adjoint subalgebra (MASA)
& Anderson--Bunce~\cite{AB81} \\

\(1_A\in B\) and \(B\) is perfect
& Shultz~\cite{Shu82} \\

\(1_A\in B\) and \(B\) is separable and semi-perfect
& Batty~\cite{Bat86} \\

\(1_A\in B\) and \(B\) is quasi-perfect
& Fujimoto~\cite{Fuj98} \\
\hline

\(1_A\in B\) and \(B\) separates the points of
\(\overline{P(A)}^{w^*}\)
& Glimm~\cite{Gli60} \\

\(A\) is separable, \(1_A\in B\), and \(B\) separates
the factorial states of \(A\)
& \mbox{Longo~\cite{Lon84}, Popa~\cite{Pop84}} \\
\hline
\end{tabularx}
\vspace{0.1in}
\caption{Known special cases and related results on
Problem~\ref{prob:SW}. The upper part lists additional
hypotheses for the pure-state version, and the lower part
lists results under stronger separation hypotheses.}
\label{tab:SW}
\end{table}

In this paper, we establish the following result, which gives an
affirmative answer to Problem~\ref{prob:SW} in the separable case
and also covers certain nonseparable cases.

\begin{thm}\label{t:main}
Let \(A\) be a \(C^*\)-algebra and let \(B\) be a \(C^*\)-subalgebra
of \(A\) that separates the points of \(P(A)\cup\{0\}\).
If either \(B\) or the quotient Banach space \(A/B\)
is separable\footnote{The quotient norm on \(A/B\) is defined by
\(\|a+B\|=\inf_{b\in B}\|a-b\|\) for every \(a\in A\).}, then \(A=B\).
\end{thm}

Since a closed subspace of a separable Banach space is separable,
Theorem~\ref{t:main} includes the case where \(A\) is separable. The
hypothesis on \(A/B\) allows both \(A\) and \(B\) to be nonseparable.

The following corollary gives a criterion for a self-adjoint
element \(a\in A\) to belong to \(B\), in terms of the right
action of \(\U(B)\) on \(A/B\).

\begin{cor}\label{c:local}
Let \(B\subseteq A\) be \(C^*\)-algebras with a common identity and suppose
that \(B\) separates \(P(A)\). A self-adjoint \(a\in A\) belongs to \(B\)
if and only if \(\{au+B:u\in\U(B)\}\) is separable in \(A/B\),
where \(\U(B)\) denotes the unitary group of \(B\).
\end{cor}

\subsection{High-level description of the proof}
We first assume that \(A\) is separable, that \(A\) and \(B\) have a
common identity, and that \(B\) separates \(P(A)\). The main idea is to
study extensions of a factor representation of \(B\). If \(B\ne A\),
we seek an irreducible representation of \(A\) whose restriction to
\(B\) is reducible. Such a representation would give two distinct pure
states of \(A\) agreeing on \(B\).  Figure~\ref{fig:proof} summarizes the proof of Theorem~\ref{t:main}.

\begin{figure}[htbp]
\centering
\begingroup

\mathsurround=0pt\relax
\thinmuskip=2mu\relax
\medmuskip=2.5mu\relax
\thickmuskip=3mu\relax
\hypersetup{linkcolor=blue}

\begin{tikzpicture}[
  font=\small,
  box/.style={
    draw=black!65,
    line width=.5pt,
    rounded corners=1.5pt,
    align=center,
    inner xsep=5pt,
    inner ysep=3.5pt,
    outer sep=0pt,
    fill=white
  },
  wide/.style={
    box,
    text width=\dimexpr.96\linewidth-10pt\relax
  },
  half/.style={
    box,
    text width=\dimexpr.48\linewidth-3mm-10pt\relax
  },
  graybox/.style={
    wide,
    fill=black!8
  },
  arrow/.style={
    -{Stealth[length=1.7mm,width=1.2mm]},
    line width=.55pt,
    draw=black!75
  },
  line/.style={
    line width=.55pt,
    draw=black!75
  }
]


\node[graybox] (start) {%
  \textbf{Assumptions}\\
  \(A\) separable,\quad
  \(1_A\in B\subsetneq A\),\quad
  \(B\) separates \(P(A)\).
};


\node[wide,below=4.5mm of start] (reduce) {%
  \textbf{Factor reduction}\\
  \(P=B^{**}c\subsetneq A^{**}c=L\),\quad
  \(P\) of type II or III
  (\cite[Lemma~2]{Sak70}).
};


\node[
  half,
  minimum height=24mm,
  anchor=north east
] (finite)
at ([xshift=-3mm,yshift=-7mm]reduce.south) {%
  \(\dim Z(L)<\infty\)\\
  \(L_*\) separable; \(L\) a factor\\
  (Lemma~\ref{l:continuity}).\\
  \(P=L\)
  (Lemmas~\ref{l:semifinite}, \ref{l:iii-small}).\\
  \emph{Contradiction:} \(P\subsetneq L\).
};


\node[
  half,
  minimum height=24mm,
  anchor=north west
] (infinite)
at ([xshift=3mm,yshift=-7mm]reduce.south) {%
  \(\dim Z(L)=\infty\)\\
  Blocks, flatness, Baire\\
  (Lemmas~\ref{l:lock}, \ref{l:orbit}, \ref{l:blocks}).\\
  \(\pi(A)'=\mathbb CI,\ 
    \pi(B)'=R\ne\mathbb CI\).\\
  \emph{Contradiction:} pure-state separation.
};

\node[
  fit=(finite)(infinite),
  inner sep=0pt,
  outer sep=0pt
] (upperpair) {};


\node[graybox,below=7mm of upperpair] (prop) {%
  \textbf{Proposition~\ref{p:separable}:}
  \(A=B\) for separable \(A\).
};


\node[
  half,
  minimum height=21mm,
  anchor=north east
] (bsep)
at ([xshift=-3mm,yshift=-7mm]prop.south) {%
  \textbf{\(B\) separable}\\
  \(C^*(B,a)=B\) for every \(a\in A\)\\
  (Proposition~\ref{p:separable}).
};


\node[
  half,
  minimum height=21mm,
  anchor=north west
] (qsep)
at ([xshift=3mm,yshift=-7mm]prop.south) {%
  \textbf{\(A/B\) separable}\\
  Separable \(C\), \(C\cap B\) separates \(P(C)\);\\
  \(C/(C\cap B)\cong A/B\) isometrically\\
  (Lemma~\ref{l:reflection}).\\
  \(C=C\cap B\) (Proposition~\ref{p:separable}).
};

\node[
  fit=(bsep)(qsep),
  inner sep=0pt,
  outer sep=0pt
] (lowerpair) {};


\node[graybox,below=7mm of lowerpair] (main) {%
  \textbf{Theorem~\ref{t:main}.}\quad
  External unitization:
  \(A^+=B^+\Rightarrow A=B\).
};


\draw[arrow] (start.south) -- (reduce.north);


\coordinate (fork1)
  at ($(reduce.south)!0.5!(upperpair.north)$);

\draw[line] (reduce.south) -- (fork1);
\draw[arrow] (fork1) -| (finite.north);
\draw[arrow] (fork1) -| (infinite.north);


\coordinate (merge1)
  at ($(upperpair.south)!0.5!(prop.north)$);

\draw[line] (finite.south) |- (merge1);
\draw[line] (infinite.south) |- (merge1);
\draw[arrow] (merge1) -- (prop.north);


\coordinate (fork2)
  at ($(prop.south)!0.5!(lowerpair.north)$);

\draw[line] (prop.south) -- (fork2);
\draw[arrow] (fork2) -| (bsep.north);
\draw[arrow] (fork2) -| (qsep.north);


\coordinate (merge2)
  at ($(lowerpair.south)!0.5!(main.north)$);

\draw[line] (bsep.south) |- (merge2);
\draw[line] (qsep.south) |- (merge2);
\draw[arrow] (merge2) -- (main.north);

\end{tikzpicture}
\endgroup
\caption{Outline of the proof of Theorem~\ref{t:main}.}
\label{fig:proof}
\end{figure}

\smallskip
\noindent\textbullet\ \textbf{Step I. Reduction to a factor inclusion.}
Suppose that \(B\subsetneq A\). By the factorial Stone--Weierstrass
theorem of Longo and Popa~\cite{Lon84,Pop84},
there are two distinct factor states of \(A\) agreeing on \(B\).
Anderson and Bunce~\cite{AB81}
show that the common restriction is a factor state of \(B\) and that
\(Z(B^{**})\subseteq Z(A^{**})\), where \(Z(M)\) denotes the center of a
von Neumann algebra \(M\). We identify \(B^{**}\) with the weak-$*$
closure of \(B\) in \(A^{**}\). The central support \(c\) of the GNS
representation of the common restriction therefore determines an inclusion
\[
                    P=B^{**}c\subsetneq A^{**}c=L,
\]
where \(P\) is a factor with separable predual. The possibility that
\(P\) is of type~I is excluded by Sakai's uniqueness theorem for
atomic restrictions \cite[Lemma~2]{Sak70};
thus \(P\) is of type~II or~III.

\smallskip
\noindent\textbullet\ \textbf{Step II. Approximation of representation
extensions.}
Let \(\rho:P\to\BH\) be an arbitrary faithful
normal representation on a separable Hilbert space \(H\).
Write \(R=\rho(P)'\) for its commutant and \(\X\) for
the space of unital representations \(\pi:A\to\BH\)
satisfying \(\pi(b)=\rho(bc)\) for every \(b\in B\). All
representations are assumed to be nondegenerate. Equipped with the
pointwise strong-$*$ topology, \(\X\) is Polish, and every
\(\pi\in\X\) factors normally through \(L\). If \(D\) is a
MASA of \(\pi(A)'\), then \(D\) is also a MASA of \(R\) by  
\cite{AB81}. Using Sakai's uniqueness theorem
\cite{Sak70}, Lemma~\ref{l:diagonal}
establishes uniqueness of the unital completely positive extension
with range in \(D'\). Lemma~\ref{l:lock} gives a finite-dimensional
version of the uniqueness assertion: if \(D_n\) are increasing
finite-dimensional subalgebras generating \(D\), then for any
neighborhood of \(\pi\), all members of \(\X\) commuting
with \(D_n\) lie in that neighborhood for sufficiently large \(n\).
For the orbit approximation, we take \(\rho\) to be the countably
infinite amplification of the standard representation of \(P\)
(see Haagerup~\cite{Haa75}), with \(H\), \(R\) and \(\X\) defined
accordingly. Lemma~\ref{l:orbit} establishes the density of the
corresponding unitary orbits in \(\X\).

\smallskip
\noindent\textbullet\ \textbf{Step III. Exclusion of a finite-dimensional
center.}
If \(Z(L)\) is finite dimensional, the separability of \(A\) implies that
the predual \(L_*\) of \(L\) is separable. Lemma~\ref{l:continuity} then shows
that \(L\) is a factor and provides a common point of norm continuity
for the vector-state maps \(\sigma\mapsto\omega_\eta\circ\sigma\) on
any nonempty extension space \(\X\) associated with a faithful normal
representation of \(P\) on a separable Hilbert space \(H\), where
\(\omega_\eta(T)=\langle T\eta,\eta\rangle\) for
\(T\in\BH\) and \(\eta\in H\). Inner products
are linear in the first variable. We treat the possible types of \(P\) separately.

If \(P\) is semifinite or of type \(\mathrm{III}_\lambda\) with
\(0\leq\lambda<1\), we construct a unital completely positive map
\(F:A\to P\) satisfying \(F(b)=bc\) for every \(b\in B\). The
construction uses invariant state extensions and, in the type~III
case, Connes' discrete decomposition
\cite{Con73} and Fej\'er approximation. The resulting equality
\(P=L\) is established in Lemma~\ref{l:semifinite} by applying
Lemma~\ref{l:retract}.

For a type \(\mathrm{III}_1\) factor \(P\), the argument is different.
Using the Connes--St{\o}rmer homogeneity theorem~\cite{CS78} and
Araki's natural-cone estimate \cite{Ara74}
(see also \cite{Haa75}), we show that the proper
inclusion \(P\subsetneq L\) forces
\(\operatorname{diam}F_\gamma=2\) in norm, for every normal state
\(\gamma\) of \(P\), where \(F_\gamma\) denotes
the set of its normal state extensions to \(L\) (Lemma~\ref{l:width}).
On the other hand, the bicentralizer theorem recently established by
Houdayer and Marrakchi~\cite{HM26}, together with the results of
Haagerup~\cite{Haa87} and
Popa~\cite{Pop81}, implies that every type
\(\mathrm{III}_1\) factor with separable predual contains a MASA
onto which there exists a faithful normal conditional expectation.
For the type~\(\mathrm{III}_1\)
argument, we use the standard representation of \(P\) on \(H=L^2(P)\)
in place of its amplification, and define \(R\) and \(\X\) accordingly.
Using a MASA with expectation in \(R\), Lemma~\ref{l:iii-small}
constructs two sequences
\(\pi_n^+,\pi_n^-\in\X\) converging to the same continuity
point \(\pi\in\X\) in the pointwise strong-$*$ topology, while
\[
    \|\omega_\eta\circ\pi_n^+-\omega_\eta\circ\pi_n^-\|>1
\]
for a fixed unit vector \(\eta\in H\). This contradicts norm continuity.
Consequently, the center of \(L\) must be infinite dimensional.

\smallskip
\noindent\textbullet\ \textbf{Step IV. Construction of an irreducible
extension.}
The infinite dimensionality of \(Z(L)\) permits us to construct
extensions by taking direct sums of representations supported on
disjoint central summands of \(L\). Returning to the countably amplified
standard representation from Step~II, with the corresponding \(H\), \(R\)
and \(\X\), Lemma~\ref{l:blocks} allows us to prescribe a finite partition of the
identity in \(R\), whose nonzero projections are all equivalent to the
identity, as central projections of the commutant of an extension.
For \(g\in R_*\) with \(g(1)=0\) and \(\epsilon>0\), consider
\[
    \{\pi\in\X:\|g|_{\pi(A)'}\|<\epsilon\}.
\]
The set is open by weak operator compactness. Its density follows
from the block construction, Popa's flatness theorem
\cite{Pop21} and the approximation
in Lemma~\ref{l:lock}. Since \(R_*\) is separable, Baire's theorem gives an
extension \(\pi\in\X\) for which every such \(g\) vanishes on
\(\pi(A)'\). Thus
\[
         \pi(A)'=\C I,\qquad \pi(B)'=R\ne\C I.
\]
This contradicts pure-state separation and proves the separable case
with a common identity (Proposition~\ref{p:separable}).

\smallskip
\noindent\textbullet\ \textbf{Step V. Separable reduction and unitization.}
If \(B\) is separable, we use the one-generator reduction of
Elliott~\cite{Ell72}: for each \(a\in A\), the algebra
\(C^*(B,a)\) is separable. Since its pure states extend to pure states
of \(A\), Proposition~\ref{p:separable} applies to
\(B\subseteq C^*(B,a)\), giving \(a\in B\).

If only \(A/B\) is separable, the main difficulty is to choose a
separable subalgebra of \(A\) for which pure-state separation is
preserved. In Lemma~\ref{l:reflection}, we use the agreement of the
atomic summands of \(B^{**}\) and \(A^{**}\)
(Bunce--Chu~\cite[Remark~4.8(a)]{BC98}) and the separability of
\(A/B\) to construct a separable unital \(C^*\)-subalgebra \(C\) of
\(A\). The natural map \(C/(C\cap B)\to A/B\) is a surjective linear
isometry. Using this isometry and the Jordan decomposition of
self-adjoint functionals, we show that a failure of pure-state
separation on \(C\) would produce a normal pure state on a summand of
\(A^{**}\) having no minimal projections. Hence \(C\cap B\) separates
\(P(C)\). Proposition~\ref{p:separable} gives \(C=C\cap B\), so
\(A/B=0\). Passing to unitizations removes the common-identity
assumption and completes the proof of Theorem~\ref{t:main}.

\subsection{Organization of the paper}
Section~\ref{s:extensions} carries out Steps~I and~II. In
Section~\ref{s:center}, we exclude a finite-dimensional center as in
Step~III. Section~\ref{s:category} uses Popa's flatness theorem and
Baire's theorem to construct the irreducible extension in Step~IV.
Section~\ref{s:quotient} proves the separable reduction in Step~V,
completes the proof of Theorem~\ref{t:main}, and establishes the local
criterion in Corollary~\ref{c:local}.

\subsection{Acknowledgments and AI tools disclosure.}
This work was supported by the China Scholarship Council.

ChatGPT was used for English-language editing and proofreading, and as an
exploratory tool for discussing possible approaches to selected parts of
the argument.  The mathematical arguments and proofs in the original manuscript were
independently developed, checked, and written by the author.

\section{Extending a factor representation}\label{s:extensions}

Throughout Sections~\ref{s:extensions}--\ref{s:category}, we assume
that \(A\) is separable, that \(A\) and \(B\) have a common identity,
and that \(B\) separates \(P(A)\).

By Anderson and Bunce \cite[Corollaries~1--3]{AB81}, we have
\begin{equation}\label{eq:center-inclusion}
    Z(B^{**})\subseteq Z(A^{**}).
\end{equation}
Moreover, the restriction of any factor state of \(A\) to \(B\) is a
factor state of \(B\), and, for every representation \(\pi\) of \(A\)
on a separable Hilbert space, every MASA of \(\pi(A)'\) is also a
MASA of \(\pi(B)'\). We shall also use the representation extension
theorem of Anderson and Bunce \cite[Theorem~6]{AB81}: if \(\sigma\)
is a cyclic representation of \(B\) and \(D\) is a MASA of
\(\sigma(B)'\), then there exists a unique representation of \(A\)
extending \(\sigma\) whose range is contained in \(D'\).

We first establish two elementary consequences of pure-state
separation that do not require separability. Every irreducible
representation of \(A\) remains irreducible upon restriction to \(B\).
In other words, for every representation \(\pi\) of \(A\),
\begin{equation}\label{eq:irreducible-restriction}
    \pi(A)'=\C I
    \quad\Longrightarrow\quad
    \pi(B)'=\C I.
\end{equation}
Indeed, suppose that \(\pi\) is irreducible but \(\pi|_B\) is
reducible. Choose unit vectors \(\xi\) and \(\eta\) in two
complementary nonzero reducing subspaces for \(\pi(B)\).
Since \(\pi\) is irreducible, the vector states associated with
\((\xi+\eta)/\sqrt{2}\) and \((\xi-\eta)/\sqrt{2}\) are pure.
The two vectors are orthogonal, so their vector states are distinct
on the algebra of bounded operators on the representation space.
By the bicommutant theorem, \(\pi(A)\) is weak operator dense in
that algebra, and hence the corresponding pure states of \(A\)
are distinct. On the other hand, for every \(b\in B\), we have
\(\langle\pi(b)\xi,\eta\rangle
=\langle\pi(b)\eta,\xi\rangle=0\).
Consequently, the two pure states agree on \(B\), contradicting
the hypothesis that \(B\) separates \(P(A)\).

Every pure state of \(B\) also has a unique state extension to \(A\).
Indeed, the Hahn--Banach theorem guarantees the existence of a
state extension. Since \(A\) and \(B\) have a common identity, the
set of state extensions of a pure state of \(B\) is a nonempty
weak-$*$ compact face of the state space of \(A\). Every extreme
point of the face is therefore a pure state of \(A\). The separation
hypothesis implies that the face contains at most one extreme point,
so the Krein--Milman theorem gives uniqueness. Thus, for any two
states \(\varphi\) and \(\psi\) of \(A\),
\begin{equation}\label{eq:unique-pure-extension}
    \varphi|_B=\psi|_B\in P(B)
    \quad\Longrightarrow\quad
    \varphi=\psi.
\end{equation}

Suppose, towards a contradiction, that \(B\ne A\).
By the factorial Stone--Weierstrass theorem of Longo and Popa
\cite{Lon84,Pop84}, there exist two distinct factor states of \(A\)
with the same restriction to \(B\). By
\cite[Corollary~3]{AB81}, the common restriction is a factor
state of \(B\). Let \(c\) be the central support in \(B^{**}\)
of the normal extension of the GNS representation associated with
the common restriction. Since the GNS representation is factorial,
\(c\) is a central atom of \(B^{**}\). It follows from
\eqref{eq:center-inclusion} that \(c\) is also central in \(A^{**}\).

The normal extensions of the two factor states to \(A^{**}\) both
take the value \(1\) at \(c\). They are therefore supported on
\(A^{**}c\). Since the two normal states agree on \(B^{**}c\)
but remain distinct on \(A^{**}c\), we obtain a proper inclusion
\begin{equation}\label{eq:factor-inclusion}
    P=B^{**}c\subsetneq A^{**}c=L,
\end{equation}
where \(P\) is a factor and \(P\) and \(L\) have common identity
\(c\). The GNS representation associated with the common restriction
induces a faithful normal representation of \(P\) on a separable
Hilbert space. Consequently, the predual \(P_*\) is separable.
Furthermore, the GNS representation of either of the two factor
states of \(A\) induces a nonzero normal factor representation of
\(L\). We regard representations of \(P\) and \(L\) as representations
of \(B\) and \(A\) via the maps \(b\mapsto bc\) and \(a\mapsto ac\),
respectively.

Let \(\rho:P\to\BH\) be an arbitrary faithful normal representation
of \(P\) on a separable Hilbert space \(H\). Set \(R=\rho(P)'\),
and let \(\X\) consist of all unital representations
\(\pi:A\to\BH\) satisfying
\begin{equation}\label{eq:model-extension}
    \pi(b)=\rho(bc),\qquad b\in B.
\end{equation}
Whenever a faithful normal representation \(\rho\) of \(P\)
is specified, the notation \(H\), \(R\) and \(\X\) refers to
the Hilbert space, commutant and representation extension space
associated with \(\rho\).

By \eqref{eq:model-extension} and the uniqueness of normal
extensions to the bidual, the normal extension of \(\pi|_B\)
to \(B^{**}\) is given by \(x\mapsto\rho(xc)\).
In particular, the normal extension of \(\pi\) to \(A^{**}\)
sends \(c\) to \(I\). Hence every \(\pi\in\X\) factors normally
through \(L\). Since \(Bc\) is weak-$*$ dense in \(P\) and
\(\rho\) is normal, we also have
\begin{equation}\label{eq:model-commutant}
    \pi(B)'=\rho(P)'=R,\qquad \pi\in\X.
\end{equation}

We equip \(\X\) with the topology of pointwise strong-\(*\)
convergence. To see that \(\X\) is Polish, choose a countable
norm-dense unital \(\mathbb Q(i)\)-subalgebra of \(A\), closed
under involution, whose intersection with \(B\) is norm dense
in \(B\). Every representation of \(A\) is determined by its
values on the chosen subalgebra. Since \(H\) is separable, every
closed operator norm ball in \(\BH\) is Polish in the
strong-\(*\) topology. The conditions of linearity, multiplicativity,
preservation of the involution, unitality and contractivity,
together with the restriction condition \eqref{eq:model-extension},
define a closed subset of the corresponding countable product
of operator balls. Here we use the strong-\(*\) continuity of
multiplication and involution on norm-bounded sets.
Contractivity ensures that every map in the closed subset extends
uniquely to a representation of \(A\). It also ensures that
pointwise strong-\(*\) convergence on the dense subalgebra is
equivalent to pointwise strong-\(*\) convergence on \(A\).
Thus \(\X\) is Polish.


The following consequence of Sakai's uniqueness theorem
\cite[Theorem~1]{Sak70} will be used repeatedly.

\begin{lem}\label{l:diagonal}
Let \(\rho\) be a faithful normal representation of \(P\) on a
separable Hilbert space, with associated extension space \(\X\).
If \(\pi\in\X\) and \(D\) is a MASA of \(\pi(A)'\), then
\(\pi\) is the unique unital completely positive map \(A\to D'\)
extending \(b\mapsto\rho(bc)\).
\end{lem}

\begin{proof}
Choose a faithful unital representation \(\tau\) of \(A\) on
a separable Hilbert space and a MASA \(D_\tau\) of \(\tau(A)'\).
Set \(\Pi=\pi\oplus\tau\) and \(E=D\oplus D_\tau\).
Since \(E\) contains the projections onto the two summands,
we have \(\Pi(A)'\cap E'=E\). Thus \(E\) is a MASA of
\(\Pi(A)'\) and \((\Pi(A)\cup E)''=E'\).

Let \(\Phi:A\to D'\) be a unital completely positive map
extending \(b\mapsto\rho(bc)\). Since \(\Pi\) is faithful,
the formula
\[
    T(\Pi(a))=\Phi(a)\oplus\tau(a),\qquad a\in A,
\]
defines a linear contraction \(T:\Pi(A)\to E'\) satisfying
\(T(\Pi(b))=\Pi(b)\) for every \(b\in B\).
By Sakai's uniqueness theorem
\cite{Sak70}, we have
\(T(\Pi(a))=\Pi(a)\) for every \(a\in A\).
Comparing the first summands gives \(\Phi=\pi\).
\end{proof}

Lemma~\ref{l:diagonal} allows us to approximate representation
extensions by imposing commutation with finite-dimensional
subalgebras of a MASA.

\begin{lem}\label{l:lock}
Let \(\rho\) be a faithful normal representation of \(P\) on a
separable Hilbert space, with associated extension space \(\X\).
Let \(\pi\in\X\), let \(D\) be a MASA of \(\pi(A)'\), and let
\((D_n)_{n\geq1}\) be an increasing sequence of finite-dimensional
unital subalgebras generating \(D\) as a von Neumann algebra.
For every neighborhood \(V\) of \(\pi\) in \(\X\), there exists
\(n\geq1\) such that every \(\sigma\in\X\) satisfying
\(D_n\subseteq\sigma(A)'\) belongs to \(V\).
\end{lem}

\begin{proof}
Suppose that the assertion fails for some open neighborhood
\(V\) of \(\pi\). For every \(n\geq1\), choose
\(\sigma_n\in\X\setminus V\) such that
\(D_n\subseteq\sigma_n(A)'\).

The set of unital completely positive maps \(\Phi:A\to\BH\)
satisfying \(\Phi(b)=\rho(bc)\) for every \(b\in B\) is compact
in the topology of pointwise weak operator convergence.
Indeed, every such map satisfies \(\|\Phi(a)\|\leq\|a\|\)
for every \(a\in A\). The closed operator balls are weak
operator compact, while linearity, unitality, complete positivity
and the prescribed restriction to \(B\) are closed conditions
in the product topology.

Let \(\Phi\) be a cluster point of \((\sigma_n)_{n\geq1}\)
in the topology of pointwise weak operator convergence.
For each fixed \(m\geq1\), the inclusion \(D_m\subseteq D_n\)
for \(n\geq m\) implies that
\(\sigma_n(A)\subseteq D_m'\). Since \(D_m'\) is weak operator
closed, passing to a convergent subnet gives
\(\Phi(A)\subseteq D_m'\). As the union of the \(D_m\)
generates \(D\) as a von Neumann algebra, we obtain
\(\Phi(A)\subseteq D'\). Lemma~\ref{l:diagonal} therefore
implies that \(\Phi=\pi\).

Since every cluster point of \((\sigma_n)_{n\geq1}\) equals
\(\pi\), compactness gives pointwise weak operator convergence
of \(\sigma_n\) to \(\pi\). For every \(a\in A\) and
\(\xi\in H\), we have
\begin{equation}\label{eq:extension-norm-convergence}
\begin{aligned}
    \|\sigma_n(a)\xi\|^2
    &=\langle\sigma_n(a^*a)\xi,\xi\rangle\\
    &\longrightarrow
    \langle\pi(a^*a)\xi,\xi\rangle
    =\|\pi(a)\xi\|^2.
\end{aligned}
\end{equation}
Pointwise weak operator convergence implies that
\(\sigma_n(a)\xi\) converges weakly to \(\pi(a)\xi\).
Together with \eqref{eq:extension-norm-convergence}, we obtain
\(\|\sigma_n(a)\xi-\pi(a)\xi\|\to0\).
Applying the same argument to \(a^*\) gives
\(\sigma_n(a)\to\pi(a)\) in the strong-\(*\) topology for
every \(a\in A\). Hence \(\sigma_n\to\pi\) in \(\X\),
contradicting the choice of \(\sigma_n\in\X\setminus V\)
for every \(n\geq1\).
\end{proof}

We also use Lemma~\ref{l:diagonal} to obtain a criterion
for equality in the factor inclusion \eqref{eq:factor-inclusion}.

\begin{lem}\label{l:retract}
If there exists a unital completely positive map \(F:A\to P\)
satisfying \(F(b)=bc\) for every \(b\in B\), then \(P=L\).
\end{lem}

\begin{proof}
Let \(\sigma\) be a nonzero normal cyclic representation of \(L\).
Since \(Ac\) is weak-$*$ dense in \(L\), normality of \(\sigma\)
implies that a cyclic vector for \(\sigma(L)\) is also cyclic
for \(\sigma(Ac)\). The separability of \(A\) therefore implies
that the representation space of \(\sigma\) is separable.
Moreover, since \(P\) is a factor, the nonzero normal
representation \(\sigma|_P\) is faithful.

Consider the representation \(a\mapsto\sigma(ac)\) of \(A\)
and the unital completely positive map \(a\mapsto\sigma(F(a))\).
Both maps extend the representation \(b\mapsto\sigma(bc)\)
of \(B\), because \(F(b)=bc\) for every \(b\in B\).
Let \(D\) be a MASA of \(\sigma(L)'\). Since
\(\sigma(P)\subseteq\sigma(L)\), the ranges of both maps are
contained in \(D'\). Applying Lemma~\ref{l:diagonal} with
\(\rho=\sigma|_P\) and \(\pi(a)=\sigma(ac)\) for \(a\in A\),
we obtain
\(\sigma(ac)=\sigma(F(a))\) for every \(a\in A\).

Since \(\sigma\) was an arbitrary nonzero normal cyclic
representation of \(L\), and normal cyclic representations
separate the points of \(L\), it follows that
\(ac=F(a)\in P\) for every \(a\in A\).
The weak-$*$ density of \(Ac\) in \(L\), together with
the weak-$*$ closedness of \(P\) in \(L\), yields \(P=L\).
\end{proof}

For the orbit approximation, we now specialize \(\rho\) to the
countably infinite amplification of the standard representation
of \(P\) in the sense of Haagerup~\cite{Haa75}, acting on
\(H=L^2(P)\otimes\ell^2\). Since \(P\) is a factor with separable
predual, \(H\) is separable and the commutant \(R=\rho(P)'\)
is a properly infinite factor. The notation \(\X\) now refers
to the extension space associated with the amplified representation.

The countably infinite amplification of every nonzero normal
representation of \(P\) on a separable Hilbert space is unitarily
equivalent to \(\rho\). Indeed, every normal cyclic representation
of \(P\) can be realized as the restriction of the standard
representation to the cyclic subspace generated by a vector in
the natural cone. Every normal representation on a separable
Hilbert space is a direct sum of at most countably many normal
cyclic representations. Consequently, every such representation
can be realized as a corner of \(\rho\) by a projection in \(R\).

If the representation is nonzero, the corresponding corner
projection is nonzero. After countably infinite amplification,
the corner projection becomes properly infinite and has central
support \(1\) in the amplified commutant. Since the amplified
commutant is a factor acting on a separable Hilbert space, the
amplified corner projection is Murray--von Neumann equivalent
to the identity. The equivalence of the projections gives unitary
equivalence of the corresponding representations. Finally, the
countably infinite amplification of \(\rho\) is itself unitarily
equivalent to \(\rho\), since
\(\ell^2\otimes\ell^2\) is unitarily equivalent to \(\ell^2\).

In particular, the restriction to \(P\) of the countably
infinite amplification of any nonzero normal representation of
\(L\) on a separable Hilbert space is unitarily equivalent to
\(\rho\). Transporting the amplified representation of \(L\)
to \(H\) by an intertwining unitary and composing it with
\(a\mapsto ac\) gives a member of \(\X\).
The existence of a nonzero normal factor representation of \(L\),
established in the construction of \eqref{eq:factor-inclusion},
therefore ensures that \(\X\ne\varnothing\).

\begin{lem}\label{l:orbit}
Let \(\rho\) be the countably infinite amplification of the
standard representation of \(P\), acting on
\(H=L^2(P)\otimes\ell^2\). Let \(\sigma\in\X\) be obtained
from the countably infinite amplification of a nonzero normal
representation of \(L\) on a separable Hilbert space by
identifying its restriction to \(P\) with \(\rho\).
Then the unitary conjugates \(u\sigma(\cdot)u^*\), \(u\in\U(R)\),
are dense in \(\X\) in the topology of pointwise strong-\(*\)
convergence.
\end{lem}

\begin{proof}
\step{1}\emph{Density of amplified representations.}
We first show that the representations obtained by transporting
countably infinite amplifications of members of \(\X\) back to
\(H\) are dense in \(\X\).

Fix \(\pi\in\X\). Since \(\rho\) is the countably infinite
amplification of the standard representation of \(P\),
the commutant \(R\) contains the algebra
\(I\otimes\mathcal B(\ell^2)\). We may therefore choose
isometries \(v_n\in R\) such that \(v_n\to I\) in the
strong-\(*\) topology and \(I-v_nv_n^*\) is
Murray--von Neumann equivalent to \(I\) in \(R\).
Indeed, on the multiplicity space \(\ell^2\), one can
choose an isometry fixing the first \(n\) basis vectors
and mapping the remaining basis vectors onto every other
basis vector in the tail. Its range has infinite-dimensional
orthogonal complement.

For each \(n\geq1\), choose isometries \(w_{n,j}\in R\),
\(j\geq1\), with mutually orthogonal range projections such that
\(\sum_{j=1}^{\infty}w_{n,j}w_{n,j}^*=I-v_nv_n^*\),
where the sum converges in the strong operator topology.
Define a representation \(\pi_n\) of \(A\) on \(H\) by
\begin{equation}\label{eq:orbit-amplification}
    \pi_n(a)
    =v_n\pi(a)v_n^*
    +\sum_{j=1}^{\infty}w_{n,j}\pi(a)w_{n,j}^*,
    \qquad a\in A,
\end{equation}
where the series converges in the strong operator topology.
By construction, \(\pi_n\) is unitarily equivalent to the
countably infinite amplification of \(\pi\).

Since \(v_n,w_{n,j}\in R=\rho(P)'\), it follows from
\eqref{eq:orbit-amplification} that
\[
\begin{aligned}
    \pi_n(b)
    &=\rho(bc)\left(
        v_nv_n^*
        +\sum_{j=1}^{\infty}w_{n,j}w_{n,j}^*
      \right)\\
    &=\rho(bc),\qquad b\in B.
\end{aligned}
\]
Thus \(\pi_n\in\X\). Moreover, for every \(a\in A\) and
\(\xi\in H\), the orthogonality of the range projections
in \eqref{eq:orbit-amplification} gives
\begin{equation}\label{eq:orbit-complement-estimate}
    \|(\pi_n(a)-v_n\pi(a)v_n^*)\xi\|
    \leq\|a\|\|(I-v_nv_n^*)\xi\|.
\end{equation}
Since \(v_n\to I\) in the strong-\(*\) topology,
\(v_n\pi(a)v_n^*\to\pi(a)\) strongly and
\(I-v_nv_n^*\to0\) strongly. By
\eqref{eq:orbit-complement-estimate}, we obtain
\(\pi_n(a)\to\pi(a)\) strongly for every \(a\in A\).
Applying the same argument to \(a^*\) yields pointwise
strong-\(*\) convergence of \(\pi_n\) to \(\pi\).
Thus the amplified representations are dense in \(\X\).

\step{2}\emph{Approximation by unitary conjugates.}
Fix \(\pi\in\X\) and consider its countably infinite amplification
\(a\mapsto\pi(a)\otimes I\) on \(H\otimes L^2[0,1]\).
We shall show that every representation obtained by transporting
this amplification back to \(H\), through a unitary intertwining
the corresponding representations of \(P\), belongs to the
closure of the unitary orbit of \(\sigma\).

Let \(D_0\) be a MASA of \(\pi(A)'\). Since the commutant
of the amplified representation is
\(\pi(A)'\bar\otimes\mathcal B(L^2[0,1])\), the algebra
\[
    D=D_0\bar\otimes L^\infty[0,1]
\]
is a MASA of the amplified commutant, where
\(L^\infty[0,1]\) acts on \(L^2[0,1]\) by multiplication.
Here \(\bar\otimes\) denotes the spatial tensor product
of von Neumann algebras.

We claim that every nonzero projection \(p\in D\) is
Murray--von Neumann equivalent to the identity in
\begin{equation}\label{eq:orbit-amplified-commutant}
    R\bar\otimes\mathcal B(L^2[0,1]).
\end{equation}
If \(R\) is of type~III, the claim follows from the
equivalence of all nonzero projections in a type~III
factor acting on a separable Hilbert space.

Suppose that \(R\) is semifinite, and let \(\tau\) be
a faithful normal semifinite trace on \(R\).
Denote by \(\operatorname{Tr}\) the usual trace on
\(\mathcal B(L^2[0,1])\). Since the finite-trace
projections of \(R\) form an increasing net with
supremum \(I\), there exists a projection \(f\in R\)
with \(\tau(f)<\infty\) such that
\[
    (f\otimes I)p(f\otimes I)\ne0.
\]
Applying the finite trace \(\tau|_{fRf}\) to the first
tensor factor of \((f\otimes I)p(f\otimes I)\) gives a
nonzero positive element of \(L^\infty[0,1]\).
Indeed, the slice map associated with the faithful
trace \(\tau|_{fRf}\) is faithful on positive elements.

As a multiplication operator on \(L^2[0,1]\), the
resulting positive element is bounded below by a
positive scalar on \(L^2(E)\) for some measurable
set \(E\subseteq[0,1]\) of positive Lebesgue measure.
Since \(L^2(E)\) is infinite dimensional, the trace
of the multiplication operator is infinite.
Consequently,
\[
\begin{aligned}
    (\tau\bar\otimes\operatorname{Tr})(p)
    &\geq
    (\tau\bar\otimes\operatorname{Tr})
    \bigl((f\otimes I)p(f\otimes I)\bigr)\\
    &=\infty.
\end{aligned}
\]
The first inequality follows from the tracial property
and the inequality \(p(f\otimes I)p\leq p\).
Since the algebra in \eqref{eq:orbit-amplified-commutant}
is a properly infinite semifinite factor acting on a
separable Hilbert space, comparison of projections by
the trace shows that \(p\) is equivalent to the identity.
This proves the claim.

Choose a unitary \(W:H\otimes L^2[0,1]\to H\) satisfying
\begin{equation}\label{eq:orbit-transport}
    W(\rho(x)\otimes I)W^*=\rho(x),\qquad x\in P.
\end{equation}
The existence of \(W\) follows from the unitary equivalence
of \(\rho\) and its countably infinite amplification.

Let \(p_1,\ldots,p_m\) be an arbitrary partition of the
identity into nonzero projections in \(D\). Since \(\sigma\)
is obtained from a countably infinite amplification,
the commutant of the representation \(W^*\sigma(\cdot)W\)
contains a partition of the identity into \(m\) nonzero
projections \(q_1,\ldots,q_m\), each equivalent to the
identity in that commutant. Such a partition is obtained
by decomposing the infinite multiplicity space of
\(\sigma\) into \(m\) infinite-dimensional subspaces.

By \eqref{eq:orbit-transport}, the commutant of
\(W^*\sigma(B)W\) is precisely the algebra in
\eqref{eq:orbit-amplified-commutant}. The projections
\(p_i\) and \(q_i\) are therefore equivalent in
\(R\bar\otimes\mathcal B(L^2[0,1])\) for every
\(1\leq i\leq m\). Choose partial isometries
\(s_1,\ldots,s_m\) in this algebra satisfying
\(s_i^*s_i=q_i\) and \(s_is_i^*=p_i\).
Since both families of projections are partitions
of the identity, \(u=\sum_{i=1}^m s_i\) is a unitary
satisfying \(uq_iu^*=p_i\) for every \(1\leq i\leq m\).
It follows that
\begin{equation}\label{eq:orbit-partition-commutation}
    [uW^*\sigma(a)Wu^*,p_i]=0,
    \qquad a\in A,\quad 1\leq i\leq m.
\end{equation}

Since \(D\) acts on a separable Hilbert space, there exists
an increasing sequence of finite-dimensional unital
subalgebras \(D_n\subseteq D\) whose union generates \(D\)
as a von Neumann algebra. Applying
\eqref{eq:orbit-partition-commutation} to the partition
of the identity determined by the minimal projections
of \(D_n\), we obtain a unitary
\(u_n\in\U(R\bar\otimes\mathcal B(L^2[0,1]))\) such that
\[
    u_nW^*\sigma(a)Wu_n^*\in D_n',
    \qquad a\in A.
\]
For every \(b\in B\), \eqref{eq:orbit-transport} gives
\[
    u_nW^*\sigma(b)Wu_n^*=\rho(bc)\otimes I.
\]
Hence the representations \(u_nW^*\sigma(\cdot)Wu_n^*\)
belong to the extension space associated with the faithful
normal representation \(x\mapsto\rho(x)\otimes I\) of \(P\).
We may thus apply Lemma~\ref{l:lock} to the amplified
target \(a\mapsto\pi(a)\otimes I\) and the sequence
\((D_n)_{n\geq1}\). It follows that
\[
    u_nW^*\sigma(a)Wu_n^*
    \longrightarrow\pi(a)\otimes I,
    \qquad a\in A,
\]
in the strong-\(*\) topology.

Conjugating by \(W\), we obtain
\[
    (Wu_nW^*)\sigma(a)(Wu_n^*)W^*
    \longrightarrow W(\pi(a)\otimes I)W^*,
    \qquad a\in A,
\]
in the strong-\(*\) topology. By
\eqref{eq:orbit-transport}, \(Wu_nW^*\in\U(R)\).
Therefore \(W(\pi(\cdot)\otimes I)W^*\) belongs to the
closure of the unitary orbit of \(\sigma\).

Since \(\pi\in\X\) and the intertwining unitary \(W\)
were arbitrary, Step~1 implies that the closure of
the unitary orbit of \(\sigma\) is all of \(\X\).
\end{proof}

\section{The center above a factor representation}\label{s:center}

If the factor \(P\) in \eqref{eq:factor-inclusion} were of
type~I, the common restriction of the two factor states
used to define \(c\) would be atomic. Sakai's uniqueness
theorem for atomic restrictions
\cite[Lemma~2]{Sak70} would then imply that the two
states coincide, a contradiction. Hence \(P\) is of type~II
or~III. We shall prove that \(Z(L)\) is infinite dimensional.

Recall that \(c\) is the common identity of \(P\) and \(L\).
For any normal functional \(\varphi\) on \(L\), we have
\begin{equation}\label{eq:center-functional-norm}
    \|\varphi\|
    =\sup_{\substack{a\in A\\\|a\|\leq1}}
      |\varphi(ac)|.
\end{equation}
Indeed, by Kaplansky's density theorem, the image of the unit
ball of \(A\) under the map \(a\mapsto ac\) is weak-$*$ dense
in the unit ball of \(L\).

Let \(\gamma\) be a normal state of \(P\), and recall that
\(F_\gamma\) denotes the set of its normal state extensions to
\(L\). The map \(\alpha\mapsto(a\mapsto\alpha(ac))\) identifies
\(F_\gamma\) with the set of all state extensions of
\(b\mapsto\gamma(bc)\) to \(A\). To see surjectivity, let
\(\varphi\) be a state extension to \(A\). By normality and
weak-$*$ density, the normal extension of \(\varphi\) to
\(A^{**}\) agrees on \(B^{**}\) with the map
\(x\mapsto\gamma(xc)\). In particular, it takes the value \(1\)
at \(c\) and is therefore supported on \(L=A^{**}c\).
The identification is isometric by
\eqref{eq:center-functional-norm}. Since the set of state
extensions of a state of \(B\) to \(A\) is weak-$*$ compact,
\(F_\gamma\) is compact in the topology of pointwise
convergence on \(A\). We use this compact topology on
\(F_\gamma\) throughout the section.

\begin{lem}\label{l:continuity}
Suppose that \(L_*\) is separable. Then \(L\) is a factor.
Moreover, let \(\rho\) be a faithful normal representation
of \(P\) on a separable Hilbert space \(H\) with nonempty
extension space \(\X\). There exists \(\pi\in\X\) at which
the map \(\sigma\mapsto\omega_\eta\circ\sigma\) is norm
continuous for every \(\eta\in H\).
\end{lem}

\begin{proof}
We first establish the continuity assertion for an arbitrary
faithful normal representation \(\rho\) as in the statement.
Fix \(\eta\in H\). Since every representation in \(\X\)
factors normally through \(L\), the map
\(\sigma\mapsto\omega_\eta\circ\sigma\) takes values in \(L_*\),
where the normal functionals on \(L\) are identified with
their restrictions to \(A\).

For each \(a\in A\), the scalar-valued map
\(\sigma\mapsto\langle\sigma(a)\eta,\eta\rangle\) is continuous
on \(\X\). By \eqref{eq:center-functional-norm}, the inverse
image of every closed norm ball in \(L_*\) under the map
\(\sigma\mapsto\omega_\eta\circ\sigma\) is closed in \(\X\).

Fix a positive integer \(k\). Since \(L_*\) is separable,
it can be covered by countably many closed norm balls of
radius \(1/k\). Consequently, \(\X\) is a countable union
of the closed inverse images of the balls. As \(\X\) is
Polish, Baire's category theorem implies that every nonempty
open subset of \(\X\) contains a nonempty open subset on
which the image of the map
\(\sigma\mapsto\omega_\eta\circ\sigma\) has norm diameter
at most \(2/k\).

For each \(k\geq1\), the union of all open subsets with
this diameter property is therefore open and dense in
\(\X\). Taking the intersection over all positive integers
\(k\), we obtain a dense \(G_\delta\) subset of \(\X\)
at every point of which the map
\(\sigma\mapsto\omega_\eta\circ\sigma\) is norm continuous.

Since \(H\) is separable, another application of Baire's
category theorem gives a point \(\pi\in\X\) at which the
vector-functional maps associated with all vectors in a
fixed countable dense subset of \(H\) are norm continuous.
For arbitrary \(\eta,\zeta\in H\) and \(\sigma\in\X\), we
have
\begin{equation}\label{eq:center-vector-functional-estimate}
    \|\omega_\eta\circ\sigma-\omega_\zeta\circ\sigma\|
    \leq(\|\eta\|+\|\zeta\|)\|\eta-\zeta\|.
\end{equation}
The estimate follows from the contractivity of \(\sigma\)
and the Cauchy--Schwarz inequality. Since the right-hand
side of \eqref{eq:center-vector-functional-estimate} is
independent of \(\sigma\), approximation by vectors in
the countable dense subset shows that
\(\sigma\mapsto\omega_\eta\circ\sigma\) is norm continuous
at \(\pi\) for every \(\eta\in H\).

We next prove that \(L\) is a factor. For this part of the
proof, take \(\rho\) to be the countably infinite
amplification of the standard representation of \(P\),
as in Lemma~\ref{l:orbit}, with \(H\), \(R\) and \(\X\)
defined accordingly. The construction in
Section~\ref{s:extensions} ensures that \(\X\) is nonempty.

Suppose that \(L\) is not a factor. Then there exists a
central projection \(z\in Z(L)\) such that \(z\ne0\) and
\(c-z\ne0\). Choose nonzero normal cyclic representations
of \(Lz\) and \(L(c-z)\), respectively. By composing
with the central compression maps, regard both as
representations of \(L\). Their representation spaces
are separable because \(A\) is separable and \(Ac\)
is weak-$*$ dense in \(L\).

After countably infinite amplification and unitary
identification of their restrictions to \(P\) with
\(\rho\), we obtain two representations
\(\sigma_1,\sigma_2\in\X\). Their normal extensions
to \(L\) are supported on \(z\) and \(c-z\), respectively.
By Lemma~\ref{l:orbit}, both unitary orbits
\[
    \{u\sigma_1(\cdot)u^*:u\in\U(R)\}
    \quad\text{and}\quad
    \{u\sigma_2(\cdot)u^*:u\in\U(R)\}
\]
are dense in \(\X\).

Let \(\pi\in\X\) be a common point of norm continuity
of the vector-functional maps, and fix a unit vector
\(\eta\in H\). The density of the first orbit and norm
continuity at \(\pi\) imply that
\(\omega_\eta\circ\pi\), regarded as a normal state of
\(L\), is a norm limit of normal states supported on
\(z\). Similarly, the density of the second orbit implies
that the same state is a norm limit of normal states
supported on \(c-z\).

However, any normal state supported on \(z\) and any
normal state supported on \(c-z\) have norm distance
\(2\), as is seen by evaluating their difference at
the self-adjoint unitary \(2z-c\) of \(L\).
This contradiction proves that \(L\) is a factor.
\end{proof}

We now consider the possible types of \(P\), beginning
with semifinite factors and factors admitting a
semifinite discrete decomposition. By Connes'
decomposition theorem
\cite[Th\'eor\`emes~4.4.1(b) and~5.3.1]{Con73},
every factor with separable predual of type
\(\mathrm{III}_\lambda\), \(0\leq\lambda<1\), can be
written as a crossed product \(T\rtimes\mathbb Z\),
where \(T\) is a semifinite von Neumann algebra.

\begin{lem}\label{l:semifinite}
Suppose that \(L_*\) is separable. If \(P\) is semifinite
or if \(P=T\rtimes\mathbb Z\) for a semifinite von Neumann
algebra \(T\), then \(L=P\).
\end{lem}

\begin{proof}
\step{1}\emph{Existence of invariant state extensions.}
Let \(T\subseteq P\) be a semifinite von Neumann subalgebra
admitting a faithful normal conditional expectation
\(E:P\to T\). We first construct a normal unital completely
positive map \(\Psi:L\to T\) extending \(E\).

Fix a faithful normal semifinite trace on \(T\).
For a nonzero projection \(e\in T\) of finite trace,
let \(\tau_e\) denote the normalized trace on \(eTe\).
Define a normal state \(\gamma\) of \(P\) by
\(\gamma(x)=\tau_e(eE(x)e)\) for \(x\in P\).
Since \(E\) is \(T\)-bimodular and \(\tau_e\) is tracial,
\(\gamma\) is invariant under conjugation by every
unitary of the form \(u+c-e\), where \(u\in\U(eTe)\).

Conjugation by the unitaries \(u+c-e\) therefore induces
an action on \(F_\gamma\) by norm isometries. We claim
that each of the corresponding transformations is also
continuous in the compact topology of \(F_\gamma\).

Fix \(u\in\U(eTe)\) and write \(v=u+c-e\).
Since \(v\) belongs to the unit ball of \(B^{**}c\),
Kaplansky's density theorem gives a net of contractions
\(b_i\in B\) such that \(b_ic\to v\) in the
\(\sigma\)-strong topology of \(P\).
For every \(\alpha\in F_\gamma\) and \(a\in A\),
the Cauchy--Schwarz inequality gives
\begin{equation}\label{eq:semifinite-conjugation-estimate}
|\alpha(v^*acv)-\alpha(b_i^*ab_ic)|
  \leq
    2\|a\|
    \gamma\bigl((v-b_ic)^*(v-b_ic)\bigr)^{1/2}.
\end{equation}
Indeed, writing
\[
    v^*acv-b_i^*ab_ic
    =(v-b_ic)^*acv
   +(b_ic)^*ac(v-b_ic),
\]
we apply the Cauchy--Schwarz inequality to each summand
and use \(\alpha|_P=\gamma\), together with the
contractivity of \(v\) and \(b_ic\).

By \(\sigma\)-strong convergence, the right-hand side
of \eqref{eq:semifinite-conjugation-estimate} tends to
zero independently of \(\alpha\in F_\gamma\).
For each \(i\), the map
\(\alpha\mapsto\alpha(b_i^*ab_ic)\) is continuous in
the compact topology of \(F_\gamma\). Thus
\(\alpha\mapsto\alpha(v^*acv)\) is a uniform limit
of continuous functions and is therefore continuous.
Since \(a\in A\) was arbitrary, conjugation by \(v\)
acts continuously on \(F_\gamma\).

We next show that \(F_\gamma\) contains a state invariant
under conjugation by \(u+c-e\) for every \(u\in\U(eTe)\).
By compactness and Zorn's lemma, there exists a minimal
nonempty compact invariant subset \(K\) of \(F_\gamma\).

Since \(L_*\) is separable, \(K\) is separable.
Moreover, by \eqref{eq:center-functional-norm}, the
intersection of a closed norm ball in \(L_*\) with \(K\)
is closed in the compact topology of \(K\).
For every \(\varepsilon>0\), cover \(K\) by countably
many closed norm balls of radius \(\varepsilon/2\).
Baire's category theorem implies that at least one
of the balls contains a nonempty relatively open
subset of \(K\). In particular, \(K\) contains a
nonempty relatively open subset of norm diameter
at most \(\varepsilon\).

By minimality of \(K\), the translates of the relatively
open subset under the action of \(\U(eTe)\) cover \(K\).
Compactness gives a finite subcover. Since the action
is by norm isometries, each translate has norm diameter
at most \(\varepsilon\). Hence \(K\) is norm totally
bounded. The set \(K\) is also norm closed in \(L_*\),
because norm convergence implies convergence in the
compact topology of \(F_\gamma\). Therefore \(K\) is
norm compact.

By the Arzel\`a--Ascoli theorem, the group of surjective
isometries of the compact metric space \(K\) is compact
in the topology of uniform convergence. In particular,
the closure of the group induced by \(\U(eTe)\) is a
compact group. Averaging the orbit of any point of \(K\)
with respect to the normalized Haar measure on this
compact group gives an invariant state
\(\alpha\in F_\gamma\). The average belongs to
\(F_\gamma\) because \(F_\gamma\) is norm closed and
convex.

\step{2}\emph{Extension of the conditional expectation.}
Let \(\alpha\in F_\gamma\) be an invariant state
constructed in Step~1. Since
\(\alpha(e)=\gamma(e)=1\), the state \(\alpha\) is
supported on \(e\). Invariance under conjugation by
\(u+c-e\), for every \(u\in\U(eTe)\), implies that
\(eTe\) is contained in the centralizer of
\(\alpha|_{eLe}\). Moreover,
\(\alpha|_{eTe}=\tau_e\).

Consider the normal GNS representation of \(eLe\)
associated with \(\alpha|_{eLe}\), and let \(\xi\)
be its cyclic unit vector. The cyclic subspace generated
by \(eTe\) is naturally identified with
\(L^2(eTe,\tau_e)\).

For each unitary \(u\in\U(eTe)\), right multiplication
by \(u\) on the dense subspace of vectors \(x\xi\),
\(x\in eLe\), is isometric. Indeed,
\[
    \|xu\xi\|^2
    =\alpha(u^*x^*xu)
    =\alpha(x^*x)
    =\|x\xi\|^2.
\]
Right multiplication by \(u\) therefore extends to
a unitary on the GNS space. The resulting right
multiplication operators commute with the left
representation of \(eLe\) and leave
\(L^2(eTe,\tau_e)\) invariant.

Since the unitaries of \(eTe\) linearly span \(eTe\),
the compression of the left representation of \(eLe\)
to \(L^2(eTe,\tau_e)\) commutes with the right
representation of \(eTe\). The commutant of the right
representation is precisely the left representation
of \(eTe\). Identifying \(eTe\) with its left
representation, the compression defines a normal
unital completely positive map
\(\Psi_e:eLe\to eTe\).

For \(x\in ePe\) and \(d_1,d_2\in eTe\), we have
\[
\begin{aligned}
    \langle\Psi_e(x)d_1,d_2\rangle
    &=\alpha(d_2^*xd_1)\\
    &=\tau_e\bigl(E(d_2^*xd_1)\bigr)\\
    &=\tau_e(d_2^*E(x)d_1),
\end{aligned}
\]
where the last equality follows from the bimodularity
of \(E\). Since \(eTe\) is dense in
\(L^2(eTe,\tau_e)\), it follows that
\(\Psi_e(x)=E(x)\) for every \(x\in ePe\).
Equivalently,
\begin{equation}\label{eq:semifinite-corner-extension}
    \Psi_e(exe)=eE(x)e,\qquad x\in P.
\end{equation}

Let \(e\) range over an increasing net of finite-trace
projections in \(T\) converging strongly to \(c\).
For each \(e\), the map \(a\mapsto\Psi_e(eace)\)
is a completely positive contraction from \(A\)
into \(T\). By \eqref{eq:semifinite-corner-extension},
\begin{equation}\label{eq:semifinite-corner-restriction}
    \Psi_e(ebce)=eE(bc)e,\qquad b\in B.
\end{equation}
Moreover, \(\Psi_e(e)=e\).

The set of completely positive contractions from
\(A\) into \(T\) is compact in the topology of
pointwise ultraweak convergence. Passing to a
convergent subnet, we obtain a completely positive
contraction from \(A\) into \(T\). Since \(e\to c\)
strongly, the limiting map takes \(1_A\) to \(c\).
It is therefore unital. By
\eqref{eq:semifinite-corner-restriction}, its
restriction to \(B\) is \(b\mapsto E(bc)\).

By duality with the predual \(T_*\), the limiting map
extends uniquely to a normal unital completely positive
map from \(A^{**}\) into \(T\). The restriction of
the normal extension to \(B^{**}\) agrees with
\(x\mapsto E(xc)\), by weak-$*$ density of \(B\)
in \(B^{**}\) and normality of \(E\).

In particular, the normal extension sends the
projection \(c\) to the identity of \(T\). Thus \(c\)
belongs to its multiplicative domain, and the normal
extension vanishes on \(A^{**}(1_A-c)\).
It consequently factors through \(L=A^{**}c\).
We have therefore constructed a normal unital
completely positive map \(\Psi:L\to T\) satisfying
\begin{equation}\label{eq:semifinite-expectation-extension}
    \Psi(x)=E(x),\qquad x\in P.
\end{equation}

\step{3}\emph{Construction of a retraction onto \(P\).}
If \(P\) is semifinite, take \(T=P\) and let \(E\)
be the identity map on \(P\). By
\eqref{eq:semifinite-expectation-extension}, the map
\(a\mapsto\Psi(ac)\) is a unital completely positive
map from \(A\) into \(P\) taking \(b\) to \(bc\)
for every \(b\in B\). Lemma~\ref{l:retract} gives
\(L=P\).

It remains to consider the crossed-product case
\(P=T\rtimes\mathbb Z\). Let \(E:P\to T\) be the
canonical faithful normal conditional expectation,
and let \(u\in P\) denote the implementing unitary.
For each positive integer \(n\), define
\begin{equation}\label{eq:semifinite-fejer-map}
    \Phi_n(x)
    =\frac1n\sum_{i,j=0}^{n-1}
       u^i\Psi(u^{-i}xu^j)u^{-j},
    \qquad x\in L.
\end{equation}
The map \(\Phi_n:L\to P\) is completely positive.
Indeed, the map
\[
    x\mapsto [u^{-i}xu^j]_{i,j=0}^{n-1}
\]
is completely positive from \(L\) into \(M_n(L)\).
Applying the matrix amplification of \(\Psi\) and
compressing by the row operator
\(\frac1{\sqrt n}(c,u,\ldots,u^{n-1})\)
gives precisely the map in
\eqref{eq:semifinite-fejer-map}.

By \eqref{eq:semifinite-expectation-extension},
\(\Psi(u^{j-i})=E(u^{j-i})\). Since
\(E(u^{j-i})=0\) for \(i\ne j\) and \(E(c)=c\),
we obtain \(\Phi_n(c)=c\). Hence \(\Phi_n\) is
unital and completely positive. It is also normal
because \(\Psi\) is normal.

For every \(t\in T\) and \(k\in\mathbb Z\),
a direct computation using
\eqref{eq:semifinite-fejer-map} and
\eqref{eq:semifinite-expectation-extension} gives
\begin{equation}\label{eq:semifinite-fourier-multiplier}
    \Phi_n(tu^k)
    =\max\left\{1-\frac{|k|}{n},0\right\}tu^k.
\end{equation}
Indeed, the conditional expectation of
\(u^{-i}tu^{k+j}\) vanishes unless \(i=k+j\).
For each pair \((i,j)\) satisfying this relation,
the corresponding summand in
\eqref{eq:semifinite-fejer-map} equals \(tu^k\).
The number of such pairs is \(\max\{n-|k|,0\}\).

Let \(\widehat\theta\) denote the dual action of \(\mathbb T\)
on \(P\), so that \(\widehat\theta_z(tu^k)=z^k tu^k\).
Set \(K_n(z)=n^{-1}|1+z+\cdots+z^{n-1}|^2\).
By \eqref{eq:semifinite-fourier-multiplier},
\[
    \Phi_n(x)=\int_{\mathbb T}
        K_n(z)\widehat\theta_z(x)\,dz,
    \qquad x\in P,
\]
where \(dz\) denotes normalized Haar measure. Indeed, both
sides define normal maps and agree on the algebraic crossed
product. For every \(x\in P\) and \(\omega\in P_*\), the
function \(z\mapsto\omega(\widehat\theta_z(x))\) is continuous.
Fej\'er's theorem therefore gives
\(\omega(\Phi_n(x))\to\omega(x)\).
Thus \(\Phi_n(x)\to x\) ultraweakly for every \(x\in P\).

Finally, consider the unital completely positive
maps \(a\mapsto\Phi_n(ac)\) from \(A\) into \(P\).
By pointwise ultraweak compactness, there is a
cluster point \(F:A\to P\), which is again unital
and completely positive. Since \(bc\in P\) for
every \(b\in B\), the ultraweak convergence of
\(\Phi_n(bc)\) to \(bc\) gives \(F(b)=bc\).
Lemma~\ref{l:retract} therefore yields \(L=P\).
\end{proof}

For type \(\mathrm{III}_1\) factors, we use the homogeneity theorem
of Connes and St{\o}rmer \cite{CS78}, which asserts that the inner
orbit of every faithful normal state of a type \(\mathrm{III}_1\)
factor with separable predual is norm dense in its faithful normal
state space. We shall also use the Araki--Powers--St{\o}rmer inequality
\cite[Theorem~4(8)]{Ara74}
(see also \cite[Lemma~2.10(2)]{Haa75}):
\begin{equation}\label{eq:iii-natural-cone}
    \|\xi_\gamma-\xi_\delta\|^2
    \leq\|\gamma-\delta\|,
\end{equation}
where \(\gamma\) and \(\delta\) are normal states of a von Neumann
algebra and \(\xi_\gamma\) and \(\xi_\delta\) are their representing
vectors in the natural cone of its standard form.

\begin{lem}\label{l:width}
If \(P\) is of type \(\mathrm{III}_1\) and \(P\subsetneq L\), then
\(\operatorname{diam}F_\delta=2\) for every normal state
\(\delta\) of \(P\), where the diameter is taken with respect
to the norm topology.
\end{lem}

\begin{proof}
Since \(P\) is a proper ultraweakly closed subalgebra of \(L\),
the Hahn--Banach theorem gives a nonzero self-adjoint normal
functional on \(L\) vanishing on \(P\). The positive and negative
parts of its Jordan decomposition have orthogonal supports
and equal norms, because \(P\) and \(L\) have a common identity.
Normalizing both parts, we obtain two normal states
\(\alpha_+\) and \(\alpha_-\) of \(L\) satisfying
\(\alpha_+|_P=\alpha_-|_P\) and
\(\|\alpha_+-\alpha_-\|=2\).

Choose a faithful normal state \(\gamma\) of \(P\).
The state \(b\mapsto\gamma(bc)\) admits a state extension to
\(A\). By the identification of \(F_\gamma\) established
above, there exists a normal state \(\alpha\in F_\gamma\).
For each \(0<\varepsilon<1\), the normal states
\((1-\varepsilon)\alpha_++\varepsilon\alpha\) and
\((1-\varepsilon)\alpha_-+\varepsilon\alpha\) have a common faithful
restriction to \(P\), and their norm distance is
\(2(1-\varepsilon)\). Consequently,
\begin{equation}\label{eq:iii-diameter-supremum}
    \sup_{\substack{\gamma\text{ faithful normal}\\
                    \text{state of }P}}
    \operatorname{diam}F_\gamma=2.
\end{equation}

We next compare the diameters of the extension sets corresponding
to different normal states of \(P\).
Let \(\gamma\) be a faithful normal state of \(P\), let \(\delta\)
be an arbitrary normal state of \(P\), and fix
\(\varphi\in F_\gamma\).

Consider the normal GNS representation of \(L\) associated with
\(\varphi\). Since \(\varphi|_P=\gamma\), the cyclic subspace
generated by \(P\) and the GNS vector of \(\varphi\) is unitarily
equivalent to the GNS representation space of \(\gamma\).
As \(\gamma\) is faithful, its natural cone vector
\(\xi_\gamma\) is cyclic for the standard representation of \(P\).
We may therefore identify the cyclic subspace with \(L^2(P)\).

Compressing the GNS representation of \(L\) to this subspace
gives a normal unital completely positive map
\(\Phi:L\to\mathcal B(L^2(P))\) whose restriction to \(P\)
is the standard representation of \(P\). Moreover,
\(\varphi(x)=\langle\Phi(x)\xi_\gamma,\xi_\gamma\rangle\)
for every \(x\in L\).

Define a normal state \(\psi\) of \(L\) by
\(\psi(x)=\langle\Phi(x)\xi_\delta,\xi_\delta\rangle\)
for \(x\in L\). Since the restriction of \(\Phi\) to \(P\)
is the standard representation, we have \(\psi|_P=\delta\),
so \(\psi\in F_\delta\). By the contractivity of \(\Phi\),
the Cauchy--Schwarz inequality and
\eqref{eq:iii-natural-cone}, we obtain
\begin{equation}\label{eq:iii-extension-perturbation}
\begin{aligned}
    \|\varphi-\psi\|
    &\leq
    (\|\xi_\gamma\|+\|\xi_\delta\|)
    \|\xi_\gamma-\xi_\delta\|\\
    &\leq 2\|\gamma-\delta\|^{1/2}.
\end{aligned}
\end{equation}

Applying \eqref{eq:iii-extension-perturbation} separately
to two arbitrary members of \(F_\gamma\) and using the
triangle inequality, we obtain
\begin{equation}\label{eq:iii-diameter-comparison}
    \operatorname{diam}F_\delta
    \geq\operatorname{diam}F_\gamma
    -4\|\gamma-\delta\|^{1/2}.
\end{equation}

For every \(u\in\U(P)\), conjugation by \(u\) induces a
surjective isometry from \(F_\gamma\) onto the extension
set corresponding to the state \(x\mapsto\gamma(u^*xu)\)
of \(P\). In particular,
\begin{equation}\label{eq:iii-diameter-invariance}
    \operatorname{diam}F_{\gamma(u^*\,\cdot\,u)}
    =\operatorname{diam}F_\gamma.
\end{equation}

Suppose first that \(\delta\) is faithful.
For any faithful normal state \(\gamma\) of \(P\),
the Connes--St{\o}rmer homogeneity theorem \cite{CS78}
provides a sequence \(u_n\in\U(P)\) such that
\(\gamma(u_n^*\,\cdot\,u_n)\to\delta\) in norm.
Combining \eqref{eq:iii-diameter-comparison} with
\eqref{eq:iii-diameter-invariance} and letting
\(n\to\infty\), we obtain
\(\operatorname{diam}F_\delta\geq\operatorname{diam}F_\gamma\).
Since \(\gamma\) was arbitrary, \eqref{eq:iii-diameter-supremum}
gives \(\operatorname{diam}F_\delta=2\).

Finally, every normal state of \(P\) is a norm limit of faithful
normal states, as one sees by taking convex combinations with
a fixed faithful normal state. Applying
\eqref{eq:iii-diameter-comparison} to such faithful normal states
gives \(\operatorname{diam}F_\delta=2\) for every normal state
\(\delta\) of \(P\).
\end{proof}

We recall a consequence of the bicentralizer theorem that
will be used in the proof of Lemma~\ref{l:iii-small}.
Let \(M\) be a type \(\mathrm{III}_1\) factor with separable
predual. By Houdayer and Marrakchi
\cite[Theorem~C]{HM26}, \(M\) has trivial bicentralizer.
Haagerup's theorem \cite[Theorem~3.1]{Haa87}
then gives a faithful normal state \(\varphi\) such that
\(M_\varphi'\cap M=\C1\).
The centralizer \(M_\varphi\) is a finite factor and admits
a \(\varphi\)-preserving faithful normal conditional
expectation from \(M\).
By Popa's theorem \cite[Theorem~3.2]{Pop81},
there exists a MASA \(D\) of \(M\) contained in \(M_\varphi\).
Composing the conditional expectation onto \(M_\varphi\)
with the trace-preserving conditional expectation from
\(M_\varphi\) onto \(D\), we obtain a faithful normal
conditional expectation from \(M\) onto \(D\).
For the relationship between the bicentralizer and the
existence of subalgebras with expectation, see also
\cite[Introduction]{AHHM20}.

\begin{lem}\label{l:iii-small}
If \(P\) is of type \(\mathrm{III}_1\) and \(L_*\) is separable,
then \(L=P\).
\end{lem}

\begin{proof}
Suppose that \(P\subsetneq L\).
Throughout this proof, take \(\rho:P\to\BH\) to be the standard
representation on \(H=L^2(P)\), and let \(R=\rho(P)'\) and
\(\X\) be the corresponding commutant and extension space.

Every nonzero normal representation of \(P\) on a separable
Hilbert space is unitarily equivalent to \(\rho\).
Indeed, every such representation can be realized as a corner
of the countably infinite amplification of the standard
representation. Since the commutant of the amplified standard
representation is a type~III factor acting on a separable
Hilbert space, all its nonzero projections are Murray--von
Neumann equivalent. In particular, the projection determining
the given representation is equivalent to the projection
determining a single copy of the standard representation.

\step{1}\emph{A MASA with a faithful normal conditional expectation
at a continuity point.}
Since \(R\) is also a type \(\mathrm{III}_1\) factor with
separable predual, the consequence of the bicentralizer
theorem established before Lemma~\ref{l:iii-small}
gives a MASA \(D_0\subseteq R\) admitting a faithful
normal conditional expectation from \(R\).

The standard representation \(\rho\) is cyclic.
Since \(Bc\) is weak-$*$ dense in \(P\), every cyclic vector
for \(\rho(P)\) is also cyclic for the representation
\(b\mapsto\rho(bc)\) of \(B\).
By the representation extension theorem of Anderson and Bunce
\cite[Theorem~6]{AB81}, there exists \(\pi_0\in\X\) such that
\(\pi_0(A)\subseteq D_0'\).
In particular, \(\X\) is nonempty.

By Lemma~\ref{l:continuity}, \(L\) is a factor, and there
exists a representation \(\pi\in\X\) at which the map
\(\sigma\mapsto\omega_\eta\circ\sigma\) is norm continuous
for every \(\eta\in H\). We claim that \(\pi(A)'\) contains
a MASA \(D\) of \(R\) admitting a faithful normal conditional
expectation from \(R\).

Since both \(\pi\) and \(\pi_0\) factor normally through \(L\),
we use the same notation for the induced normal representations
of \(L\). Both representations are faithful because \(L\)
is a factor.

The countably infinite amplification of \(\pi_0\) is unitarily
equivalent to the countably infinite amplification of the standard
representation of \(L\). On the other hand, every normal
representation of \(L\) on a separable Hilbert space can be
realized as a corner of the amplified standard representation.
Consequently, \(\pi\) is unitarily equivalent to the restriction
of the countably infinite amplification of \(\pi_0\) to
\(q(H\otimes\ell^2)\), where \(q\) is a nonzero projection in
\[
    Q=\pi_0(A)'\bar\otimes\mathcal B(\ell^2).
\]
The algebra \(Q\) is a properly infinite factor.

Let \(D_\infty\) be the spatial tensor product of \(D_0\)
and the diagonal MASA of \(\mathcal B(\ell^2)\).
By \eqref{eq:model-commutant}, we have
\(\pi_0(A)'\subseteq\pi_0(B)'=R\).
Since \(D_0\subseteq\pi_0(A)'\) and \(D_0\) is a MASA of \(R\),
it is also a MASA of \(\pi_0(A)'\).
It follows that \(D_\infty\) is a MASA of both \(Q\) and
\(R\bar\otimes\mathcal B(\ell^2)\).

Taking the spatial tensor product of the faithful normal
conditional expectation from \(R\) onto \(D_0\) and the
canonical diagonal expectation on \(\mathcal B(\ell^2)\)
gives a faithful normal conditional expectation from
\(R\bar\otimes\mathcal B(\ell^2)\) onto \(D_\infty\).
Its restriction to \(Q\) is a faithful normal conditional
expectation from \(Q\) onto \(D_\infty\).

We now show that there exists a projection \(d\in D_\infty\)
Murray--von Neumann equivalent to \(q\) in \(Q\).

If \(Q\) is of type~III, any nonzero projection in \(D_\infty\)
is equivalent to \(q\).

The factor \(Q\) cannot be of type~I. Indeed, if \(Q\)
were of type~I, then \(\pi_0(A)''\) would also be a type~I
factor. Thus \(\pi_0\) would be a multiple of an irreducible
representation of \(A\). By
\eqref{eq:irreducible-restriction}, its restriction to \(B\)
would be a multiple of an irreducible representation of \(B\),
and hence \(\pi_0(B)''\) would be of type~I. This contradicts
the equality \(\pi_0(B)''=\rho(P)\), since \(P\) is of
type~III.

It remains to consider the case where \(Q\) is of type
\(\mathrm{II}_\infty\). Let \(\tau\) be a faithful normal
semifinite trace on \(Q\).
Composing the conditional expectation from \(Q\) onto
\(D_\infty\) with a faithful normal state of \(D_\infty\)
gives a faithful normal state of \(Q\) whose centralizer
contains \(D_\infty\).

Let \(h\) be the density of this state with respect to \(\tau\).
Since the state centralizes \(D_\infty\), the uniqueness of
the trace density implies that \(h\) commutes with every
unitary in \(D_\infty\). As \(D_\infty\) is a MASA of \(Q\),
the spectral projections of \(h\) belong to \(D_\infty\).
Furthermore, faithfulness of the state implies that the
spectral projections \(1_{[1/n,\infty)}(h)\), \(n\geq1\),
increase strongly to the identity. They have finite trace,
because
\[
    \tau\bigl(1_{[1/n,\infty)}(h)\bigr)
    \leq n\tau(h)=n.
\]
Thus the restriction of \(\tau\) to \(D_\infty\) is semifinite.

Moreover, \(D_\infty\) is diffuse. Otherwise, a nonzero
minimal projection of \(D_\infty\) would also be minimal
in \(Q\), by the maximal abelianness of \(D_\infty\),
contrary to the fact that \(Q\) is of type~II.
The restriction of \(\tau\) to \(D_\infty\) is therefore
a diffuse faithful normal semifinite trace.

If \(\tau(q)<\infty\), the diffuse trace on \(D_\infty\)
provides a projection \(d\in D_\infty\) satisfying
\(\tau(d)=\tau(q)\).
If \(\tau(q)=\infty\), we take \(d=I\).
In both cases, comparison of projections in the semifinite
factor \(Q\) shows that \(d\) and \(q\) are Murray--von
Neumann equivalent.

Choose a partial isometry \(w\in Q\) such that
\(w^*w=q\) and \(ww^*=d\).
Since \(w\) commutes with the amplified representation
of \(A\), it implements a unitary equivalence between the
restrictions of that representation to \(q(H\otimes\ell^2)\)
and \(d(H\otimes\ell^2)\). The equivalence also intertwines
the corresponding representations of \(P\).

Since \(d\in D_\infty\), compressing the conditional expectation
from \(R\bar\otimes\mathcal B(\ell^2)\) onto \(D_\infty\)
gives a faithful normal conditional expectation
\[
    d(R\bar\otimes\mathcal B(\ell^2))d
    \longrightarrow dD_\infty d.
\]
The algebra \(dD_\infty d\) is a MASA of the domain of
the compressed expectation. Moreover, it is contained
in the commutant of the restriction of the amplified
representation of \(A\) to \(d(H\otimes\ell^2)\).

Transporting the compressed expectation to \(H\) through
the unitary equivalence with \(\pi\), we obtain a MASA
\(D\) of \(R\) satisfying
\begin{equation}\label{eq:iii-expected-masa}
    D\subseteq\pi(A)',
    \qquad
    \text{there exists a faithful normal conditional
    expectation }R\to D.
\end{equation}
The claim is proved.

\step{2}\emph{Approximation of normal state extensions by vector
states.}
Let \(\delta\) be a normal state of \(P\), and let
\(\pi_\delta\) be its GNS representation on the Hilbert space
\(H_\delta\), with cyclic unit vector \(\zeta\).
We show that the vector states at \(\zeta\) of normal
representations of \(L\) extending \(\pi_\delta\) are norm
dense in \(F_\delta\).

Fix \(\alpha\in F_\delta\) and consider its normal GNS
representation. Since \(A\) is separable and \(Ac\)
is weak-$*$ dense in \(L\), the GNS representation space
of \(\alpha\) is separable.
Its restriction to \(P\) is a nonzero normal representation
of \(P\), and hence is unitarily equivalent to \(\pi_\delta\).

Transporting the GNS representation of \(\alpha\) to
\(H_\delta\), we obtain a normal representation \(\sigma\)
of \(L\) extending \(\pi_\delta\) and a unit vector
\(\xi\in H_\delta\) such that
\[
    \alpha(x)=\langle\sigma(x)\xi,\xi\rangle,
    \qquad x\in L.
\]
Since \(\alpha|_P=\delta\), the vectors \(\xi\) and \(\zeta\)
give the same vector state on \(\pi_\delta(P)\).

The linear map
\[
    \pi_\delta(x)\zeta\longmapsto\pi_\delta(x)\xi,
    \qquad x\in P,
\]
is therefore well defined and isometric.
By cyclicity of \(\zeta\), it extends to an isometry
\(v\in\pi_\delta(P)'\) satisfying \(v\zeta=\xi\).

Since \(\pi_\delta(P)'\) is a type~III factor,
\(v\) is a strong operator limit of unitaries in
\(\pi_\delta(P)'\).
Indeed, choose an increasing sequence of proper projections
\(e_n\in\pi_\delta(P)'\) converging strongly to \(I\).
The projections \(I-e_n\) and \(I-ve_nv^*\) are nonzero
and hence equivalent in \(\pi_\delta(P)'\).
Consequently, the partial isometry \(ve_n\) extends to
a unitary \(u_n\in\pi_\delta(P)'\).
Since \(u_ne_n=ve_n\), we have
\(\|(u_n-v)\eta\|\leq2\|(I-e_n)\eta\|\) for every
\(\eta\in H_\delta\). Hence \(u_n\to v\) strongly.

For each \(n\geq1\), the normal representation
\(x\mapsto u_n^*\sigma(x)u_n\) of \(L\) extends
\(\pi_\delta\), because \(u_n\in\pi_\delta(P)'\).
Moreover,
\[
\begin{aligned}
    \|\omega_\zeta\circ(u_n^*\sigma(\cdot)u_n)-\alpha\|
    &=\|\omega_{u_n\zeta}\circ\sigma
         -\omega_\xi\circ\sigma\|\\
    &\leq2\|u_n\zeta-\xi\|
    \longrightarrow0.
\end{aligned}
\]
Since \(\alpha\in F_\delta\) was arbitrary, the desired
norm density follows.

\step{3}\emph{A contradiction to norm continuity.}
By \eqref{eq:iii-expected-masa}, there exists a faithful normal
conditional expectation from \(R\) onto \(D\).
Composing the expectation with a faithful normal state of \(D\)
gives a faithful normal state of \(R\) whose centralizer
contains \(D\).

Let \(\eta\in H\) be the unit vector representing this state
in the natural cone of the standard form of \(R\).
Since the state is faithful, \(\eta\) is cyclic and separating
for both \(R\) and \(\rho(P)\).

Choose an increasing sequence of finite-dimensional unital
subalgebras \(D_n\subseteq D\) whose union generates \(D\)
as a von Neumann algebra.
At a fixed level \(n\), let \(p_1,\ldots,p_m\) be the minimal
projections of \(D_n\), so that
\(\sum_{i=1}^m p_i=I\).
The dependence of \(m\) and the projections \(p_i\) on \(n\)
is suppressed while the level \(n\) is fixed.

Let \(J\) be the modular conjugation in the standard form.
Since \(JRJ=\rho(P)\), there exist mutually orthogonal
projections \(q_1,\ldots,q_m\in P\) determined by
\(\rho(q_i)=Jp_iJ\) for \(1\leq i\leq m\).
Moreover, \(\sum_{i=1}^m q_i=c\).

Let \(\Delta\) be the modular operator associated with
\(R\) and the cyclic separating vector \(\eta\).
Since \(p_i\) belongs to the centralizer of the state
represented by \(\eta\), we have
\(\Delta^{it}p_i\eta=p_i\eta\) for every \(t\in\mathbb R\).
Consequently, \(\Delta^{1/2}p_i\eta=p_i\eta\).
The Tomita identity \(J\Delta^{1/2}p_i\eta=p_i\eta\),
together with \(J\eta=\eta\), gives
\begin{equation}\label{eq:iii-centralizer-vector}
    p_i\eta=Jp_iJ\eta=\rho(q_i)\eta,
    \qquad 1\leq i\leq m.
\end{equation}

Since \(\eta\) is separating for \(R\), we have
\(p_i\eta\ne0\) for every \(1\leq i\leq m\).
On \(p_iH\), consider the unit vector
\(\zeta_i=p_i\eta/\|p_i\eta\|\).
Since \(\rho(P)\eta\) is dense in \(H\) and \(p_i\in R\),
the vector \(\zeta_i\) is cyclic for the restriction of
\(\rho\) to \(p_iH\).
By \eqref{eq:iii-centralizer-vector}, we also have
\(\rho(q_i)\zeta_i=\zeta_i\).
Consequently, the normal state
\(\omega_{\zeta_i}\circ\rho\) of \(P\) is supported on \(q_i\).

By Lemma~\ref{l:width}, the set of normal state extensions
of \(\omega_{\zeta_i}\circ\rho\) to \(L\) has norm diameter
\(2\). Since \(\zeta_i\) is cyclic for the restriction of
\(\rho\) to \(p_iH\), Step~2 allows us to choose two normal
representations \(\sigma_i^+\) and \(\sigma_i^-\) of \(L\)
on \(p_iH\), both extending the restriction of \(\rho\),
such that their vector states
\(\alpha_i^\pm=\omega_{\zeta_i}\circ\sigma_i^\pm\)
satisfy
\begin{equation}\label{eq:iii-block-state-distance}
    \|\alpha_i^+-\alpha_i^-\|>1,
    \qquad 1\leq i\leq m.
\end{equation}

For each \(n\geq1\), form the direct sums of the
representations \(\sigma_i^+\) and \(\sigma_i^-\)
corresponding to the partition determined by \(D_n\).
Since \(H=\bigoplus_{i=1}^m p_iH\), the direct sums act
on \(H\), and both restrict to \(\rho\) on \(P\).
Composing them with the map \(a\mapsto ac\) gives two
representations \(\pi_n^+,\pi_n^-\in\X\).

By construction, \(D_n\subseteq(\pi_n^\pm(A))'\).
Since \(D\) is a MASA of \(\pi(A)'\) by
\eqref{eq:iii-expected-masa}, Lemma~\ref{l:lock}
implies that
\begin{equation}\label{eq:iii-representation-convergence}
    \pi_n^+\longrightarrow\pi,
    \qquad
    \pi_n^-\longrightarrow\pi
\end{equation}
in the topology of pointwise strong-\(*\) convergence.

The orthogonal decomposition of \(H\) associated with
\(D_n\) gives
\[
    \omega_\eta\circ\pi_n^\pm
    =\sum_{i=1}^m\|p_i\eta\|^2\alpha_i^\pm,
\]
where the normal states on \(L\) are identified with
their restrictions to \(A\).

We claim that
\begin{equation}\label{eq:iii-orthogonal-norm-identity}
    \|\omega_\eta\circ\pi_n^+
       -\omega_\eta\circ\pi_n^-\|
    =\sum_{i=1}^m\|p_i\eta\|^2
       \|\alpha_i^+-\alpha_i^-\|.
\end{equation}
Indeed, since \(\alpha_i^+\) and \(\alpha_i^-\) extend
the normal state \(\omega_{\zeta_i}\circ\rho\) of \(P\),
we have \(\alpha_i^\pm(q_i)=1\).
Consequently, both normal states are supported on \(q_i\),
so their difference is supported on the corner \(q_iLq_i\).

The triangle inequality gives the upper bound in
\eqref{eq:iii-orthogonal-norm-identity}.
For the reverse inequality, for each \(1\leq i\leq m\),
let \(s_i\in q_iLq_i\) be the sign of the self-adjoint
normal functional \(\alpha_i^+-\alpha_i^-\).
Then \(\|s_i\|\leq1\) and
\[
    (\alpha_i^+-\alpha_i^-)(s_i)
    =\|\alpha_i^+-\alpha_i^-\|.
\]
Since the projections \(q_i\) are mutually orthogonal,
the operator \(\sum_{i=1}^m s_i\) is a self-adjoint
contraction in \(L\). Evaluating the difference of
the two vector states at this contraction and using
\eqref{eq:center-functional-norm}, we obtain the reverse
inequality in \eqref{eq:iii-orthogonal-norm-identity}.

Combining \eqref{eq:iii-block-state-distance} with
\eqref{eq:iii-orthogonal-norm-identity}, and using
\(\sum_{i=1}^m\|p_i\eta\|^2=1\), we obtain
\begin{equation}\label{eq:iii-uniform-state-separation}
    \|\omega_\eta\circ\pi_n^+
       -\omega_\eta\circ\pi_n^-\|>1,
    \qquad n\geq1.
\end{equation}

On the other hand, since \(\pi\) is a point of norm
continuity of the map
\(\sigma\mapsto\omega_\eta\circ\sigma\),
\eqref{eq:iii-representation-convergence} gives
\[
    \|\omega_\eta\circ\pi_n^\pm
       -\omega_\eta\circ\pi\|\longrightarrow0.
\]
The triangle inequality therefore implies that
\(\|\omega_\eta\circ\pi_n^+
-\omega_\eta\circ\pi_n^-\|\to0\), contradicting
\eqref{eq:iii-uniform-state-separation}.
Hence \(L=P\).
\end{proof}

We are now in a position to exclude a finite-dimensional
center of \(L\). Suppose that \(Z(L)\) is finite dimensional.
Then \(L\) is a finite direct sum of factors.
Each factor summand admits a faithful normal cyclic
representation: the normal GNS representation associated
with any normal state of a factor is faithful.
Moreover, the corresponding GNS representation space
is separable, because \(A\) is separable and \(Ac\)
is weak-$*$ dense in \(L\).

Taking the direct sum of the faithful normal cyclic
representations of the finitely many factor summands,
we obtain a faithful normal representation of \(L\)
on a separable Hilbert space. It follows that \(L_*\)
is separable.

Since \(P\) is a factor of type~II or~III, Connes'
discrete decomposition theorem
\cite[Th\'eor\`emes~4.4.1(b) and~5.3.1]{Con73}
and Lemmas~\ref{l:semifinite} and~\ref{l:iii-small}
give \(P=L\), contradicting \eqref{eq:factor-inclusion}.
We have therefore proved that
\begin{equation}\label{eq:infinite-center}
    \dim Z(L)=\infty.
\end{equation}
In particular, by \eqref{eq:infinite-center}, the center
of \(L\) contains a partition of its identity into
arbitrarily many nonzero projections.

\section{An irreducible extension}\label{s:category}

Throughout this section, we work with the countably infinite
amplification \(\rho\) of the standard representation of \(P\)
on \(H=L^2(P)\otimes\ell^2\), as in Lemma~\ref{l:orbit}.
Let \(R=\rho(P)'\) and let \(\X\) be the associated representation
extension space. Since \(P\) is of type~II or~III, \(R\) is a
properly infinite continuous factor. Our aim is to construct
an irreducible representation in \(\X\), whose restriction to
\(B\) necessarily has commutant \(R\) by
\eqref{eq:model-commutant}.

By Popa's flatness theorem
\cite[Lemma~5.2(2) and Theorem~5.5(1)]{Pop21},
if \(Q\) is a continuous factor with separable predual and
\(D\) is a MASA of \(Q\), then for every \(g\in Q_*\) with
\(g(1)=0\) and every \(\epsilon>0\), there exists
\(u\in\U(Q)\) such that
\begin{equation}\label{eq:category-flatness}
    \|g|_{uDu^*}\|<\epsilon.
\end{equation}

The infinite dimensionality of \(Z(L)\), established in
\eqref{eq:infinite-center}, allows us to construct representation
extensions with prescribed central projections in their
commutants.

\begin{lem}\label{l:blocks}
Let \(1=\sum_{i=1}^m p_i\) be a partition of the identity in
\(R\) such that each \(p_i\) is Murray--von Neumann equivalent
to \(1\) in \(R\). If \(Z(L)\) contains \(m\) mutually orthogonal
nonzero projections, then there exists \(\sigma\in\X\) such
that every \(p_i\) is central in \(\sigma(A)'\).
\end{lem}

\begin{proof}
Choose mutually orthogonal nonzero projections
\(z_1,\ldots,z_m\in Z(L)\). For each \(1\leq i\leq m\),
choose a nonzero normal cyclic representation of \(Lz_i\).
Its representation space is separable because \(A\) is
separable and \(Acz_i\) is weak-$*$ dense in \(Lz_i\).
Composing with the central compression \(x\mapsto xz_i\)
gives a nonzero normal representation of \(L\).

Since \(P\) is a factor, the restriction of this representation
to \(P\) is faithful. By the amplification property established
in Section~\ref{s:extensions}, the restriction to \(P\) of its
countably infinite amplification is unitarily equivalent to
\(\rho\). Moreover, since \(p_i\) is equivalent to \(1\) in
\(R=\rho(P)'\), the restriction of \(\rho\) to \(p_iH\)
is unitarily equivalent to \(\rho\).

We may therefore transport the amplified representation of
\(Lz_i\) to a normal representation \(\sigma_i\) of \(L\)
on \(p_iH\) satisfying
\(\sigma_i(x)=\rho(x)|_{p_iH}\) for every \(x\in P\).
By construction, \(\sigma_i(z_i)\) is the identity on
\(p_iH\), whereas \(\sigma_i(z_j)=0\) whenever \(j\ne i\).

Define a representation \(\sigma\) of \(A\) on
\(H=\bigoplus_{i=1}^m p_iH\) by
\[
    \sigma(a)=\bigoplus_{i=1}^m\sigma_i(ac),
    \qquad a\in A.
\]
For every \(b\in B\), we have
\[
    \sigma(b)
    =\bigoplus_{i=1}^m\rho(bc)|_{p_iH}
    =\rho(bc).
\]
Hence \(\sigma\in\X\).

Let \(\widetilde\sigma=\bigoplus_{i=1}^m\sigma_i\) be the
resulting normal representation of \(L\).
Since \(Ac\) is ultraweakly dense in \(L\), we have
\(\widetilde\sigma(L)=\sigma(A)''\).
By construction, \(\widetilde\sigma(z_i)=p_i\) for every
\(1\leq i\leq m\). Since \(z_i\in Z(L)\), it follows that
\[
    p_i\in Z(\sigma(A)'')=Z(\sigma(A)'),
    \qquad 1\leq i\leq m.
\]
\end{proof}

\begin{prop}\label{p:separable}
Let \(B\subseteq A\) be \(C^*\)-algebras with a common identity.
If \(A\) is separable and \(B\) separates \(P(A)\), then \(A=B\).
\end{prop}

\begin{proof}
Suppose, towards a contradiction, that \(B\subsetneq A\).
Let \(P\subsetneq L\) be the factor inclusion in
\eqref{eq:factor-inclusion}. We work with the countably
amplified standard representation \(\rho\) of \(P\)
fixed at the beginning of this section.

\step{1}\emph{Openness of the commutant condition.}
We show that, for every \(g\in R_*\) satisfying \(g(1)=0\)
and every \(\epsilon>0\), the set
\begin{equation}\label{eq:category-open-condition}
    \{\pi\in\X:\|g|_{\pi(A)'}\|<\epsilon\}
\end{equation}
is open in \(\X\).

Since \(\X\) is Polish, it suffices to show that the complement
of \eqref{eq:category-open-condition} is sequentially closed.
Suppose that \(\pi_j\to\pi\) in \(\X\) and that
\(\|g|_{\pi_j(A)'}\|\geq\epsilon\) for every \(j\geq1\).
By \eqref{eq:model-commutant}, we have
\(\pi_j(A)'\subseteq R\).
The unit ball of \(\pi_j(A)'\) is weak operator compact,
and \(g\), being normal, is weak operator continuous on
norm-bounded subsets of \(R\). Hence there exists a
contraction \(x_j\in\pi_j(A)'\) satisfying
\(|g(x_j)|\geq\epsilon\).

Passing to a subsequence, we may assume that \(x_j\)
converges in the weak operator topology to a contraction
\(x\in R\), since \(H\) is separable.
For every \(a\in A\), the definition of the topology of
\(\X\) gives
\(\pi_j(a)\to\pi(a)\) in the strong-\(*\) topology.
Since \(x_j\pi_j(a)=\pi_j(a)x_j\), and multiplication
of a bounded weakly convergent net by a bounded
strong-\(*\) convergent net on either side preserves
weak operator convergence, we obtain
\(x\pi(a)=\pi(a)x\). Thus \(x\in\pi(A)'\).

Normality of \(g\) gives
\[
    \|g|_{\pi(A)'}\|
    \geq |g(x)|
    =\lim_j|g(x_j)|
    \geq\epsilon.
\]
Therefore the complement of
\eqref{eq:category-open-condition} is closed, which proves
that the set in \eqref{eq:category-open-condition} is open.

\step{2}\emph{Density via flatness and disjoint central summands.}
We now prove that the set in
\eqref{eq:category-open-condition} is dense in \(\X\).
Let \(V\) be a nonempty open subset of \(\X\).

Recall that the construction of \eqref{eq:factor-inclusion}
provides a nonzero normal factor representation of \(L\)
on a separable Hilbert space. By Lemma~\ref{l:orbit},
there exists \(\pi\in V\) unitarily equivalent to the
countably infinite amplification of this factor
representation, regarded as a representation of \(A\).

The commutant \(Q=\pi(A)'\) is a properly infinite factor
with separable predual. Moreover, \(Q\) cannot be of
type~I. Indeed, if \(Q\) were of type~I, then
\(\pi(A)''\) would also be a type~I factor, and
\(\pi\) would be a multiple of an irreducible
representation of \(A\). By
\eqref{eq:irreducible-restriction}, its restriction to
\(B\) would be a multiple of an irreducible representation
of \(B\). Consequently, \(\pi(B)''\) would be of type~I,
contrary to the fact that \(\pi(B)''=\rho(P)\) is of
type~II or~III. Thus \(Q\) is a continuous factor.

Since \(\pi\) is a countably infinite amplification,
it is unitarily equivalent to its own countably infinite
amplification. The product-MASA construction in the proof
of Lemma~\ref{l:orbit} therefore gives a MASA \(D\) of
\(Q\) such that every nonzero projection in \(D\) is
Murray--von Neumann equivalent to \(1\) in \(R\).
Here the unitary equivalence used to transport the product
MASA to \(H\) also intertwines the corresponding
representations of \(P\).

Applying \eqref{eq:category-flatness} to the normal
functional \(g|_Q\), we may replace \(D\) by a unitary
conjugate inside \(Q\) and assume that
\begin{equation}\label{eq:category-small-masa}
    \|g|_D\|<\epsilon.
\end{equation}
Since \(Q\subseteq R\), conjugation by a unitary in \(Q\)
preserves the equivalence of every nonzero projection
in \(D\) to \(1\) in \(R\).

By Anderson and Bunce \cite[Corollary~1]{AB81},
\(D\) is also a MASA of \(\pi(B)'=R\).
Choose an increasing sequence of finite-dimensional
unital subalgebras \(D_n\subseteq D\) whose union
generates \(D\) as a von Neumann algebra.
Since \(D\) is a MASA of \(R\), we have
\[
    \bigcap_{n=1}^{\infty}(R\cap D_n')
    =R\cap D'=D.
\]

The unit balls of \(R\cap D_n'\) form a decreasing
sequence of weak operator compact sets whose intersection
is the unit ball of \(D\). Since \(g\) is weak operator
continuous on the unit ball of \(R\), it follows that
\begin{equation}\label{eq:category-commutant-norm-limit}
    \lim_{n\to\infty}\|g|_{R\cap D_n'}\|
    =\|g|_D\|.
\end{equation}
Indeed, the restriction norms form a decreasing sequence
bounded below by \(\|g|_D\|\). For each \(n\geq1\),
choose a contraction in \(R\cap D_n'\) at which the
corresponding restriction norm is attained. Every weak
operator cluster point of the resulting sequence belongs
to the unit ball of \(D\). Evaluating \(g\) at such a
cluster point shows that the limit cannot exceed
\(\|g|_D\|\), proving
\eqref{eq:category-commutant-norm-limit}.

By \eqref{eq:category-small-masa} and
\eqref{eq:category-commutant-norm-limit}, we have
\(\|g|_{R\cap D_n'}\|<\epsilon\) for all sufficiently
large \(n\). Moreover, since \(\pi\in V\), Lemma~\ref{l:lock}
ensures that every representation in \(\X\) commuting
with \(D_n\) belongs to \(V\) for all sufficiently large
\(n\). We may therefore fix \(n\geq1\) such that
\begin{equation}\label{eq:category-partition-conditions}
\begin{gathered}
    \|g|_{R\cap D_n'}\|<\epsilon,\\
    \{\sigma\in\X:D_n\subseteq\sigma(A)'\}\subseteq V.
\end{gathered}
\end{equation}

Let \(p_1,\ldots,p_m\) be the minimal projections of
\(D_n\). Every \(p_i\) is nonzero and belongs to \(D\),
so each \(p_i\) is equivalent to \(1\) in \(R\).
By \eqref{eq:infinite-center}, \(Z(L)\) contains
\(m\) mutually orthogonal nonzero projections.
Lemma~\ref{l:blocks} therefore provides a representation
\(\sigma\in\X\) such that
\(p_i\in Z(\sigma(A)')\) for every \(1\leq i\leq m\).

Since \(D_n\) is generated by \(p_1,\ldots,p_m\),
we obtain
\[
    D_n\subseteq Z(\sigma(A)').
\]
In particular, \(D_n\subseteq\sigma(A)'\), and hence
\(\sigma\in V\) by \eqref{eq:category-partition-conditions}.

Furthermore, every operator in \(\sigma(A)'\) commutes
with \(D_n\). Together with
\(\sigma(A)'\subseteq\sigma(B)'=R\), this gives
\(\sigma(A)'\subseteq R\cap D_n'\).
Consequently, \eqref{eq:category-partition-conditions}
implies that
\[
    \|g|_{\sigma(A)'}\|
    \leq\|g|_{R\cap D_n'}\|
    <\epsilon.
\]
Thus \(\sigma\in V\) and \(\sigma\) belongs to the set in
\eqref{eq:category-open-condition}.
Since \(V\) was arbitrary, the set in
\eqref{eq:category-open-condition} is dense in \(\X\).

\step{3}\emph{Baire category and irreducibility.}
Since \(R\) acts on a separable Hilbert space, its
predual \(R_*\) is separable. The closed hyperplane
\(\{g\in R_*:g(1)=0\}\) is therefore separable.
Choose a countable norm-dense subset
\(\{g_j:j\geq1\}\) of this hyperplane.

By Steps~1 and~2, for every pair of positive integers
\(j,k\), the set
\[
    \{\pi\in\X:\|g_j|_{\pi(A)'}\|<1/k\}
\]
is open and dense in \(\X\). Since \(\X\) is a nonempty
Polish space, Baire's category theorem gives a representation
\(\pi\in\X\) satisfying
\[
    \|g_j|_{\pi(A)'}\|<1/k,
    \qquad j,k\geq1.
\]
Letting \(k\to\infty\), we obtain
\(g_j|_{\pi(A)'}=0\) for every \(j\geq1\).
By norm density of \(\{g_j:j\geq1\}\), it follows that
\begin{equation}\label{eq:category-annihilation}
    g|_{\pi(A)'}=0
    \quad\text{for every }g\in R_*\text{ with }g(1)=0.
\end{equation}

We now show that \(\pi(A)'=\C I\).
Fix a normal state \(\varphi\) of \(R\).
For any \(g\in R_*\), the normal functional
\(g-g(1)\varphi\) vanishes at the identity.
By \eqref{eq:category-annihilation}, for every
\(x\in\pi(A)'\), we have
\[
    g(x)=g(1)\varphi(x)=g(\varphi(x)I).
\]
Since \(R_*\) separates the points of \(R\) and
\(\pi(A)'\subseteq R\), we conclude that
\(x=\varphi(x)I\). Hence \(\pi(A)'=\C I\), and
\(\pi\) is irreducible.

On the other hand, \eqref{eq:model-commutant} gives
\[
    \pi(B)'=R\ne\C I,
\]
because \(R\) is a continuous factor.
This contradicts \eqref{eq:irreducible-restriction}.
We conclude that \(A=B\).
\end{proof}

\section{A separable Banach quotient}\label{s:quotient}

We now drop the separability assumptions on \(A\) and \(B\),
retaining the common identity until the unitization argument.
To apply Proposition~\ref{p:separable}, we need a separable
unital \(C^*\)-subalgebra \(C\subseteq A\) such that
\(C\cap B\) separates \(P(C)\). The difficulty is that
the restriction of a pure state to a subalgebra need not
be pure.

By \eqref{eq:unique-pure-extension}, \(B\) has the pure
extension property in \(A\).
Since \(1_A\in B\), the algebra \(B\) separates
\(P(A)\cup\{0\}\).
Let \(z_B\) and \(z_A\) be the atomic central projections
of \(B^{**}\) and \(A^{**}\), respectively.
By Bunce and Chu
\cite[Remark~4.8(a)]{BC98}, specifically the
implication \textup{(iii)}\(\Rightarrow\)\textup{(ii)}, we have
\(B^{**}z_B=A^{**}z_A\).
Since the identities of these two summands coincide,
\(z_B=z_A=:z_{\mathrm{at}}\). In particular,
\begin{equation}\label{eq:reflection-atomic-summand}
    B^{**}z_{\mathrm{at}}=A^{**}z_{\mathrm{at}}.
\end{equation}

\begin{lem}\label{l:reflection}
Let \(B\subseteq A\) be \(C^*\)-algebras with a common identity.
Suppose that \(A/B\) is separable and that \(B\) separates
\(P(A)\). Then there exists a separable unital \(C^*\)-subalgebra
\(C\subseteq A\) such that \(C\cap B\) separates \(P(C)\) and
the natural map \(C/(C\cap B)\to A/B\) is a surjective linear
isometry.
\end{lem}

\begin{proof}
Let \(B^\perp=\{h\in A^*:h|_B=0\}\) be the annihilator of
\(B\). We identify \(B^\perp\) with the space of normal
functionals on \(A^{**}\) vanishing on \(B^{**}\).
For every self-adjoint \(h\in B^\perp\), write
\(h=h_+-h_-\) for its Jordan decomposition and set
\(|h|=h_++h_-\).

Let \(e\) be the supremum of the support projections of
\(|h|\) as \(h\) ranges over the self-adjoint elements of
\(B^\perp\). We first establish that
\begin{equation}\label{eq:reflection-central-support}
    e\in Z(A^{**})\cap B^{**},
    \qquad
    ez_{\mathrm{at}}=0.
\end{equation}

For every \(u\in\U(B^{**})\), conjugation by \(u\) preserves
the self-adjoint part of \(B^\perp\). Since the support projection
of the absolute value of a self-adjoint normal functional
transforms under conjugation by the corresponding unitary,
the family of support projections defining \(e\) is invariant
under conjugation by \(u\). Hence \(ueu^*=e\) for every
\(u\in\U(B^{**})\), which implies that \(e\) commutes with
\(B^{**}\).

By the definition of \(e\), every self-adjoint element of
\(B^\perp\) vanishes on both \((1-e)A^{**}\) and
\(A^{**}(1-e)\). Since every element of \(B^\perp\) is a
complex linear combination of self-adjoint elements of
\(B^\perp\), both spaces are annihilated by \(B^\perp\).
The annihilator of \(B^\perp\) in \(A^{**}\) is precisely
\(B^{**}\). Consequently,
\[
    (1-e)A^{**}\subseteq B^{**},
    \qquad
    A^{**}(1-e)\subseteq B^{**}.
\]
In particular, \(1-e\in B^{**}\), so \(e\in B^{**}\).

Since \(e\) commutes with \(B^{**}\), the inclusion
\((1-e)A^{**}\subseteq B^{**}\) gives
\((1-e)xe=e(1-e)x=0\) for every \(x\in A^{**}\).
Taking adjoints, we also obtain \(ex(1-e)=0\) for every
\(x\in A^{**}\). Thus \(ex=xe\) for every \(x\in A^{**}\),
and hence \(e\in Z(A^{**})\).

By \eqref{eq:reflection-atomic-summand}, every functional
in \(B^\perp\) vanishes on \(A^{**}z_{\mathrm{at}}\).
Since \(z_{\mathrm{at}}\) is central, the positive and
negative parts of every self-adjoint \(h\in B^\perp\)
also vanish on \(A^{**}z_{\mathrm{at}}\).
It follows that the support projection of \(|h|\) is
orthogonal to \(z_{\mathrm{at}}\). Taking the supremum
over all self-adjoint \(h\in B^\perp\) proves
\eqref{eq:reflection-central-support}.
In particular, the von Neumann algebra \(eA^{**}\)
has no nonzero minimal projection.

\step{1}\emph{Countable generation of \(eB^{**}\).}
For every \(u\in\U(B)\), right multiplication by \(u\)
induces a surjective linear isometry of \(A/B\), given by
\(x+B\mapsto xu+B\). Indeed, since \(Bu=B\), we have
\[
    \|xu+B\|
    =\inf_{b\in B}\|xu-b\|
    =\inf_{b\in B}\|x-bu^*\|
    =\|x+B\|.
\]
The inverse is induced by right multiplication by \(u^*\).

Since \(A/B\) is separable, the pointwise norm topology on
the set of surjective linear isometries of \(A/B\) is
second countable and metrizable. To see this, choose a
countable norm-dense subset of \(A/B\). Evaluation on the
chosen subset identifies the space of isometries with a
subspace of a countable product of copies of \(A/B\).
The induced topology is the pointwise norm topology on
the entire quotient, because all the isometries have
operator norm one.

Consequently, there exists a countable set
\(U_0\subseteq\U(B)\) such that the right multiplication
maps induced by the elements of \(U_0\) are dense,
in the pointwise norm topology, among the right
multiplication maps induced by \(\U(B)\).

We claim that
\begin{equation}\label{eq:reflection-countable-generation}
    \overline{C^*(eU_0,e)}^{w^*}=eB^{**}.
\end{equation}
Here \(eU_0=\{eu:u\in U_0\}\), and \(e\) is the identity
of \(eB^{**}\).

Fix \(u\in\U(B)\). By the choice of \(U_0\), there exists
a sequence \((u_j)_{j\geq1}\) in \(U_0\) such that
\begin{equation}\label{eq:reflection-quotient-convergence}
    \|xu_j-xu+B\|\longrightarrow0,
    \qquad x\in A.
\end{equation}

Choose an ultraweakly convergent subnet of \((u_j)\) in
the unit ball of \(B^{**}\), with limit \(v\).
Fix a self-adjoint \(h\in B^\perp\).
By \eqref{eq:reflection-quotient-convergence},
\[
    h(x(v-u))=0,\qquad x\in A.
\]
By normality and the weak-$*$ density of \(A\) in \(A^{**}\),
the same identity holds for every \(x\in A^{**}\).
Let \(s\) be the sign of \(h\), so that
\(h(sy)=|h|(y)\) for every \(y\in A^{**}\).
Taking \(x=s(v-u)^*\), we obtain
\[
    |h|((v-u)^*(v-u))=0.
\]
Hence \(v-u\) annihilates the support projection of \(|h|\).
Since \(e\) is the supremum of these support projections
as \(h\) ranges over the self-adjoint elements of
\(B^\perp\), it follows that \((v-u)e=0\).
By the centrality of \(e\), we have \(eu=ev\).
Thus \(eu\) is an ultraweak limit of elements of \(eU_0\).

It follows that the von Neumann algebra generated by
\(eU_0\), with identity \(e\), contains \(eu\) for every
\(u\in\U(B)\). Since \(B\) is linearly spanned by its
unitaries and \(B\) is weak-$*$ dense in \(B^{**}\),
we obtain \eqref{eq:reflection-countable-generation}.

\step{2}\emph{Construction of a quotient-preserving separable
subalgebra.}
Choose representatives in \(A\) of a countable norm-dense
subset of \(A/B\). Let \(C_0\) be the unital \(C^*\)-subalgebra
of \(A\) generated by the chosen representatives and \(U_0\).
Since the generating set is countable, \(C_0\) is separable.

We construct inductively an increasing sequence of separable
unital \(C^*\)-subalgebras \(C_n\subseteq A\).
Suppose that \(C_n\) has been constructed.
Choose a countable norm-dense subset of \(C_n\).
For every element \(x\) of the chosen subset, choose a
sequence \((b_{x,j})_{j\geq1}\) in \(B\) such that
\[
    \|x-b_{x,j}\|\longrightarrow\dist(x,B).
\]
Let \(C_{n+1}\) be the \(C^*\)-subalgebra of \(A\) generated
by \(C_n\) and all the elements \(b_{x,j}\).
The algebra \(C_{n+1}\) is separable and contains \(C_n\).

Set
\[
    C=\overline{\bigcup_{n=0}^{\infty}C_n}^{\|\cdot\|}.
\]
Then \(C\) is a separable unital \(C^*\)-subalgebra of \(A\)
containing \(U_0\) and the chosen representatives of the
dense subset of \(A/B\).

For every element \(x\) belonging to one of the countable
dense subsets used in the construction, we have
\(b_{x,j}\in C\cap B\) for every \(j\geq1\).
Consequently,
\[
    \dist(x,B)
    \leq\dist(x,C\cap B)
    \leq\lim_{j\to\infty}\|x-b_{x,j}\|
    =\dist(x,B).
\]
Since the union of the chosen countable dense subsets is
norm dense in \(C\), and both distance functions are
Lipschitz continuous, we obtain
\begin{equation}\label{eq:reflection-distance-equality}
    \dist(x,C\cap B)=\dist(x,B),
    \qquad x\in C.
\end{equation}

By \eqref{eq:reflection-distance-equality}, the natural
linear map
\begin{equation}\label{eq:reflection-quotient-isometry}
\begin{aligned}
    C/(C\cap B)&\longrightarrow A/B,\\
    x+(C\cap B)&\longmapsto x+B
\end{aligned}
\end{equation}
is an isometry. Its range is dense because \(C\) contains
the chosen representatives of a norm-dense subset of
\(A/B\). Moreover, its range is closed because
\(C/(C\cap B)\) is a Banach space.
Hence the map in \eqref{eq:reflection-quotient-isometry}
is surjective, which gives
\begin{equation}\label{eq:reflection-linear-sum}
    A=B+C.
\end{equation}

Since \(U_0\subseteq C\cap B\), it follows from
\eqref{eq:reflection-countable-generation} that
\begin{equation}\label{eq:reflection-B-density}
    \overline{e(C\cap B)}^{w^*}=eB^{**}.
\end{equation}
Indeed, \(e(C\cap B)\) is a unital \(C^*\)-subalgebra of
\(eB^{**}\) containing \(eU_0\).

By \eqref{eq:reflection-linear-sum}, every element of
\(eA\) is the sum of an element of \(eB\) and an element
of \(eC\). On the other hand,
\eqref{eq:reflection-B-density} gives
\[
    eB\subseteq eB^{**}
    =\overline{e(C\cap B)}^{w^*}
    \subseteq\overline{eC}^{w^*}.
\]
Since the weak-$*$ closure of \(eC\) is a linear space,
we conclude that \(eA\subseteq\overline{eC}^{w^*}\).
The weak-$*$ density of \(eA\) in \(eA^{**}\) therefore
yields
\begin{equation}\label{eq:reflection-C-density}
    \overline{eC}^{w^*}=eA^{**}.
\end{equation}

\step{3}\emph{Preservation of pure-state separation.}
It remains to prove that \(C\cap B\) separates \(P(C)\).
Suppose, towards a contradiction, that there exist two
distinct pure states \(\varphi,\psi\in P(C)\) such that
\(\varphi|_{C\cap B}=\psi|_{C\cap B}\).
Set \(h_0=\varphi-\psi\).

We first observe that the positive part \((h_0)_+\) of the
Jordan decomposition of \(h_0\) is a nonzero scalar multiple
of a pure state of \(C\).

If the GNS representations of \(\varphi\) and \(\psi\)
are unitarily inequivalent, then the normal extensions of
\(\varphi\) and \(\psi\) to \(C^{**}\) have orthogonal central
supports. In this case, \((h_0)_+=\varphi\).

If their GNS representations are unitarily equivalent,
then \(\varphi\) and \(\psi\) can be realized as vector
states in the same irreducible representation of \(C\).
The von Neumann algebra generated by the irreducible
representation is the algebra of all bounded operators
on the representation space. In this realization, \(h_0\) is represented by the difference
of the rank-one projections onto two distinct one-dimensional
subspaces. This difference is a nonzero self-adjoint operator
of rank two and trace zero. Its positive part therefore
has rank one, so \((h_0)_+\) is a positive scalar multiple
of a pure vector state of \(C\).

In either case, we have
\begin{equation}\label{eq:reflection-pure-positive-part}
    \frac{(h_0)_+}{\|(h_0)_+\|}\in P(C).
\end{equation}

Since \(h_0\) vanishes on \(C\cap B\), it induces a
self-adjoint bounded linear functional on \(C/(C\cap B)\)
with norm \(\|h_0\|\).
By the surjective linear isometry in
\eqref{eq:reflection-quotient-isometry}, this functional
corresponds to a bounded linear functional on \(A/B\)
with the same norm. Composing with the quotient map
from \(A\) onto \(A/B\), we obtain a functional
\(h\in B^\perp\) satisfying
\begin{equation}\label{eq:reflection-functional-extension}
    h|_C=h_0,
    \qquad
    \|h\|=\|h_0\|.
\end{equation}
Since the map in \eqref{eq:reflection-quotient-isometry}
preserves the involution, \(h\) is self-adjoint.

Write \(h=h_+-h_-\) for its Jordan decomposition.
By \eqref{eq:reflection-functional-extension},
\(h_+|_C-h_-|_C=h_0\).
Both \(h_+|_C\) and \(h_-|_C\) are positive functionals
on \(C\). Since \(C\) contains the identity of \(A\),
we also have
\[
\begin{aligned}
    \|h_+|_C\|+\|h_-|_C\|
    &=h_+(1)+h_-(1)\\
    &=\|h\|
    =\|h_0\|.
\end{aligned}
\]
By uniqueness of the norm-minimal decomposition of a
self-adjoint functional as a difference of positive
functionals, it follows that
\begin{equation}\label{eq:reflection-jordan-restriction}
    h_+|_C=(h_0)_+,
    \qquad
    h_-|_C=(h_0)_-.
\end{equation}

By the definition of \(e\), the normal positive
functional \(h_+\) on \(A^{**}\) is supported on \(e\).
We may therefore regard \(h_+\) as a normal positive
functional on \(eA^{**}\), with no change of norm.

Let \(\theta\) be a positive functional on \(eA^{**}\)
satisfying \(0\leq\theta\leq h_+\).
Since \(\theta\) is dominated by a normal positive
functional, it is normal. Moreover, the positive
functional \(x\mapsto\theta(ex)\) on \(C\) satisfies
\[
    0\leq\theta(e\,\cdot)\leq h_+|_C=(h_0)_+.
\]
By \eqref{eq:reflection-pure-positive-part} and
\eqref{eq:reflection-jordan-restriction}, there exists
\(t\in[0,1]\) such that
\[
    \theta(ex)=t h_+(x)=t h_+(ex),
    \qquad x\in C.
\]
By normality of \(\theta\) and \(h_+\), together with
the weak-$*$ density in \eqref{eq:reflection-C-density},
we obtain \(\theta=t h_+\) on \(eA^{**}\).

Thus every positive functional on \(eA^{**}\) dominated
by \(h_+\) is a scalar multiple of \(h_+\).
By the characterization of pure states in terms of
dominated positive functionals, \(h_+/\|h_+\|\) is a
normal pure state of \(eA^{**}\).
The support projection of a normal pure state of a
von Neumann algebra is a nonzero minimal projection.
This contradicts \eqref{eq:reflection-central-support},
which implies that \(eA^{**}\) has no nonzero minimal
projection.

We conclude that \(C\cap B\) separates \(P(C)\).
Together with \eqref{eq:reflection-quotient-isometry},
this completes the proof.
\end{proof}

\Needspace{3\baselineskip}
We now prove Theorem~\ref{t:main}. For the case where \(B\)
is separable, we use the one-generator reduction of Elliott
\cite[p.~355]{Ell72}.

\begin{proof}[Proof of Theorem~\ref{t:main}]
First suppose that \(A\) and \(B\) have a common identity.

Assume that \(B\) is separable, and fix \(a\in A\).
The \(C^*\)-subalgebra \(C^*(B,a)\) of \(A\) is separable.
Every pure state of \(C^*(B,a)\) extends to a pure state
of \(A\). Indeed, the set of state extensions of a pure
state of \(C^*(B,a)\) is a nonempty weak-$*$ compact
face of the state space of \(A\), and every extreme
point of the face is a pure state of \(A\).

Since \(B\) separates \(P(A)\), it follows that \(B\)
separates \(P(C^*(B,a))\). Otherwise, two distinct pure
states of \(C^*(B,a)\) agreeing on \(B\) would have
distinct pure extensions to \(A\) agreeing on \(B\).
Applying Proposition~\ref{p:separable} to the inclusion
\(B\subseteq C^*(B,a)\), we obtain \(C^*(B,a)=B\).
In particular, \(a\in B\). Since \(a\in A\) was
arbitrary, we conclude that \(A=B\).

Assume now that \(A/B\) is separable.
By Lemma~\ref{l:reflection}, there exists a separable
unital \(C^*\)-subalgebra \(C\subseteq A\) such that
\(C\cap B\) separates \(P(C)\) and the natural map
\(C/(C\cap B)\to A/B\) is a surjective linear isometry.
Since \(C\) and \(C\cap B\) have a common identity,
Proposition~\ref{p:separable} gives \(C=C\cap B\).
Consequently, \(C/(C\cap B)=0\), and hence \(A/B=0\).
Thus \(A=B\).

It remains to remove the common-identity assumption.
Pass to the external unitizations \(B^+\subseteq A^+\),
adjoining a new identity even when \(A\) or \(B\)
is already unital.

Every irreducible representation of \(A^+\) either
vanishes on the ideal \(A\) or restricts to a nondegenerate
irreducible representation of \(A\). Consequently, the
restriction map from \(P(A^+)\) to \(P(A)\cup\{0\}\)
is a bijection. The pure state corresponding to \(0\)
is the character of \(A^+\) annihilating \(A\), whereas
the pure state corresponding to a member of \(P(A)\)
is its unique state extension to \(A^+\).

Since \(B\) separates the points of \(P(A)\cup\{0\}\),
it follows that \(B^+\) separates \(P(A^+)\).

If \(B\) is separable, then \(B^+\) is separable.
If \(A/B\) is separable, the natural map
\[
\begin{aligned}
    A/B&\longrightarrow A^+/B^+,\\
    a+B&\longmapsto a+B^+
\end{aligned}
\]
is a surjective linear contraction, because every
element of \(A^+\) differs from an element of \(A\)
by a scalar multiple of the identity, which belongs
to \(B^+\). Hence \(A^+/B^+\) is separable.

Since \(A^+\) and \(B^+\) have a common identity,
the common-identity case established in the proof
gives \(A^+=B^+\). Intersecting both algebras with
\(A\), we obtain \(A=B\).
\end{proof}

\begin{proof}[Proof of Corollary~\ref{c:local}]
If \(a\in B\), then \(\{au+B:u\in\U(B)\}=\{0\}\),
which is clearly separable.

Conversely, suppose that \(\{au+B:u\in\U(B)\}\)
is separable. Since \(a=a^*\), taking adjoints
induces an isometry between the right orbit
\(\{au+B:u\in\U(B)\}\) and the left orbit
\(\{ua+B:u\in\U(B)\}\). Thus the left orbit is
also separable.

Left and right multiplication by unitaries of \(B\)
induce surjective linear isometries of \(A/B\).
Choose countable families \((u_i)_{i\geq1}\) and
\((v_j)_{j\geq1}\) in \(\U(B)\) such that
\(\{u_i a+B:i\geq1\}\) and \(\{av_j+B:j\geq1\}\)
are norm dense in the left and right orbits,
respectively.

For every \(u,v\in\U(B)\) and all \(i,j\geq1\),
the triangle inequality gives
\begin{equation}\label{eq:local-double-orbit-estimate}
\begin{aligned}
    \|uav-u_iav_j+B\|
    &\leq\|(u-u_i)av+B\|
         +\|u_i a(v-v_j)+B\|\\
    &=\|ua-u_i a+B\|
         +\|av-av_j+B\|.
\end{aligned}
\end{equation}
The last equality follows from the isometric actions
of left and right multiplication by unitaries of \(B\).

By \eqref{eq:local-double-orbit-estimate}, the set
\(S=\{u_iav_j:i,j\geq1\}\) is countable and satisfies
\begin{equation}\label{eq:local-double-orbit-density}
    \overline{\{s+B:s\in S\}}^{\|\cdot\|}
    =
    \overline{\{uav+B:u,v\in\U(B)\}}^{\|\cdot\|}.
\end{equation}

For each \(n\geq0\), let \(F_n\) be the linear span of
the words in \(B\) and \(a\) containing at most \(n\)
occurrences of \(a\). Let \(q:A\to A/B\) be the quotient
map. We prove by induction that
\(\overline{q(F_n)}\) is separable.

For \(n=0\), this follows from \(F_0=B\).
Suppose that \(n\geq1\) and that \(\overline{q(F_{n-1})}\)
is separable. Since \(B\) is linearly spanned by its
unitaries, every word containing exactly \(n\) occurrences
of \(a\) is a linear combination of words of the form
\[
    u_0au_1a\cdots au_n
    =(u_0au_1)(au_2)\cdots(au_n),
    \qquad u_0,\ldots,u_n\in\U(B).
\]
By \eqref{eq:local-double-orbit-density}, each factor
can be approximated in norm by an element of the form
\(s_i+b_i\), where \(s_i\in S\) and \(b_i\in B\).
In the expansion of \(\prod_{i=1}^n(s_i+b_i)\),
every term except \(\prod_{i=1}^n s_i\) belongs to
\(F_{n-1}\). Therefore
\[
    q(F_n)\subseteq
    \overline{\operatorname{span}\Bigl(
        q(F_{n-1})\cup
        \{q(s_1\cdots s_n):s_1,\ldots,s_n\in S\}
    \Bigr)}^{\|\cdot\|}.
\]
The right-hand side is separable by the induction
hypothesis and the countability of \(S\). Hence
\(\overline{q(F_n)}\) is separable.

Let \(C=C^*(B,a)\). Since \(a=a^*\), the union
\(\bigcup_{n=0}^{\infty}F_n\) is norm dense in \(C\).
The natural inclusion \(C/B\to A/B\) is isometric,
and \(\bigcup_{n=0}^{\infty}q(F_n)\) is norm dense in
its image. Consequently, \(C/B\) is separable.

Every pure state of \(C\) has a pure state extension
to \(A\), by the compact-face argument used in the
proof of Theorem~\ref{t:main}. Since \(B\) separates
\(P(A)\), it follows that \(B\) separates \(P(C)\).
As \(B\) and \(C\) have a common identity, \(B\)
also separates the points of \(P(C)\cup\{0\}\).

Applying Theorem~\ref{t:main} to the inclusion
\(B\subseteq C\), we conclude that \(C=B\).
Since \(a\in C\), we obtain \(a\in B\).
\end{proof}


\begin{thebibliography}{AHHM20}

\bibitem[Ake69]{Ake69}
C.~A. Akemann, \emph{The general Stone--Weierstrass problem},
J. Funct. Anal. \textbf{4} (1969), no.~2, 277--294.
\doi{10.1016/0022-1236(69)90015-9}.

\bibitem[AB81]{AB81}
J.~Anderson and J.~W. Bunce,
\emph{Stone--Weierstrass theorems for separable \(C^*\)-algebras},
J. Operator Theory \textbf{6} (1981), no.~2, 363--374.
\href{https://jot.theta.ro/jot/archive/1981-006-002/1981-006-002-007.pdf}{Full text}.

\bibitem[AHHM20]{AHHM20}
H.~Ando, U.~Haagerup, C.~Houdayer, and A.~Marrakchi,
\emph{Structure of bicentralizer algebras and inclusions of type
\(\mathrm{III}\) factors},
Math. Ann. \textbf{376} (2020), no.~3--4, 1145--1194.
\doi{10.1007/s00208-019-01939-9}.

\bibitem[Ara74]{Ara74}
H.~Araki, \emph{Some properties of modular conjugation operator of von
Neumann algebras and a non-commutative Radon--Nikodym theorem with a chain
rule},
Pacific J. Math. \textbf{50} (1974), no.~2, 309--354.
\doi{10.2140/pjm.1974.50.309}.

\bibitem[Bat86]{Bat86}
C.~J.~K. Batty, \emph{Semi-perfect \(C^*\)-algebras and the
Stone--Weierstrass problem},
J. London Math. Soc. (2) \textbf{34} (1986), no.~1, 97--110.
\doi{10.1112/jlms/s2-34.1.97}.

\bibitem[Bun80]{Bun80}
J.~W. Bunce, \emph{Approximating maps and a Stone--Weierstrass theorem
for \(C^*\)-algebras},
Proc. Amer. Math. Soc. \textbf{79} (1980), no.~4, 559--563.
\doi{10.1090/S0002-9939-1980-0572301-5}.

\bibitem[BC98]{BC98}
L.~J. Bunce and C.-H. Chu, \emph{Unique extension of pure states of
\(C^*\)-algebras},
J. Operator Theory \textbf{39} (1998), no.~2, 319--338.
\href{https://jot.theta.ro/jot/archive/1998-039-002/1998-039-002-007.pdf}{Full text}.

\bibitem[Con73]{Con73}
A.~Connes, \emph{Une classification des facteurs de type \(\mathrm{III}\)},
Ann. Sci. \'Ec. Norm. Sup\'er. (4) \textbf{6} (1973),
no.~2, 133--252.
\doi{10.24033/asens.1247}.

\bibitem[CS78]{CS78}
A.~Connes and E.~St{\o}rmer, \emph{Homogeneity of the state space of factors
of type \(\mathrm{III}_1\)},
J. Funct. Anal. \textbf{28} (1978), no.~2, 187--196.
\doi{10.1016/0022-1236(78)90085-X}.

\bibitem[Ell72]{Ell72}
G.~A. Elliott, \emph{Another weak Stone--Weierstrass theorem for
\(C^*\)-algebras},
Canad. Math. Bull. \textbf{15} (1972), no.~3, 355--357.
\doi{10.4153/CMB-1972-064-x}.

\bibitem[Fuj98]{Fuj98}
I.~Fujimoto, \emph{A Gelfand--Naimark theorem for \(C^*\)-algebras},
Pacific J. Math. \textbf{184} (1998), no.~1, 95--119.
\doi{10.2140/pjm.1998.184.95}.

\bibitem[Gli60]{Gli60}
J.~Glimm, \emph{A Stone--Weierstrass theorem for \(C^*\)-algebras},
Ann. of Math. (2) \textbf{72} (1960), no.~2, 216--244.
\doi{10.2307/1970133}.

\bibitem[Haa75]{Haa75}
U.~Haagerup, \emph{The standard form of von Neumann algebras},
Math. Scand. \textbf{37} (1975), 271--283.
\doi{10.7146/math.scand.a-11606}.

\bibitem[Haa87]{Haa87}
U.~Haagerup, \emph{Connes' bicentralizer problem and uniqueness of the
injective factor of type \(\mathrm{III}_1\)},
Acta Math. \textbf{158} (1987), 95--148.
\doi{10.1007/BF02392257}.

\bibitem[HM26]{HM26}
C.~Houdayer and A.~Marrakchi, \emph{The classification of flows on
\(\mathrm{II}_1\) factors and Connes' bicentralizer problem},
\href{https://arxiv.org/abs/2609.11462v2}{arXiv:2609.11462v2}, 2026.

\bibitem[Kap51]{Kap51}
I.~Kaplansky, \emph{The structure of certain operator algebras},
Trans. Amer. Math. Soc. \textbf{70} (1951), no.~2, 219--255.
\doi{10.1090/S0002-9947-1951-0042066-0}.

\bibitem[Lon84]{Lon84}
R.~Longo, \emph{Solution of the factorial Stone--Weierstrass conjecture.
An application of the theory of standard split \(W^*\)-inclusions},
Invent. Math. \textbf{76} (1984), no.~1, 145--155.
\doi{10.1007/BF01388497}.

\bibitem[Pop81]{Pop81}
S.~Popa, \emph{On a problem of R.~V. Kadison on maximal abelian
\(*\)-subalgebras in factors},
Invent. Math. \textbf{65} (1981), no.~2, 269--281.
\doi{10.1007/BF01389015}.

\bibitem[Pop84]{Pop84}
S.~Popa, \emph{Semiregular maximal abelian \(*\)-subalgebras and the
solution to the factor state Stone--Weierstrass problem},
Invent. Math. \textbf{76} (1984), no.~1, 157--161.
\doi{10.1007/BF01388498}.

\bibitem[Pop21]{Pop21}
S.~Popa, \emph{On ergodic embeddings of factors},
Comm. Math. Phys. \textbf{384} (2021), 971--996.
\doi{10.1007/s00220-020-03865-3}.

\bibitem[Sak70]{Sak70}
S.~Sakai, \emph{On the Stone--Weierstrass theorem of \(C^*\)-algebras},
T\^ohoku Math. J. (2) \textbf{22} (1970), no.~2, 191--199.
\doi{10.2748/tmj/1178242812}.

\bibitem[Shu82]{Shu82}
F.~W. Shultz, \emph{Pure states as a dual object for \(C^*\)-algebras},
Comm. Math. Phys. \textbf{82} (1982), no.~4, 497--509.
\doi{10.1007/BF01961237}.

\end{thebibliography}
\end{document}